\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{joint}{Theorem}[section]
\numberwithin{equation}{section}
\newtheorem{schtheorem}[joint]{Theorem}
\newtheorem{schlemma}[joint]{Lemma}
\newcommand{\scheps}{\varepsilon}
\newcommand{\schflow}{\operatorname{flow}}
\newcommand{\schcap}[1]{M_{#1}}
\newtheorem{scotheorem}[joint]{Theorem}
\newtheorem{scolemma}[joint]{Lemma}
\newtheorem{scoproposition}[joint]{Proposition}
\newcommand{\scoE}{\mathbb E}
\newcommand{\scoP}{\mathbb P}
\newcommand{\scoeps}{\varepsilon}
\newcommand{\scoind}[1]{\mathbf 1\{#1\}}
\newcommand{\scolen}[1]{|#1|}
\newtheorem{theorem}[joint]{Theorem}
\newtheorem{lemma}[joint]{Lemma}
\newtheorem{proposition}[joint]{Proposition}
\newcommand{\queS}{\mathcal S}
\newcommand{\queC}{\mathcal C}
\newcommand{\queR}{\mathcal R}
\newcommand{\queP}{\mathbb P}
\newcommand{\queE}{\mathbb E}
\newcommand{\queEc}{\mathbb E'}
\newcommand{\queosc}{\operatorname{osc}}
\newcommand{\queeps}{\varepsilon}
\newtheorem{lnkthm}[joint]{Theorem}
\newtheorem{lnklem}[joint]{Lemma}
\theoremstyle{remark}
\newtheorem{lnkrem}[joint]{Remark}
\newcommand{\lnkZ}{\mathbb Z}
\newcommand{\lnkR}{\mathbb R}
\newcommand{\lnkP}{\mathbb P}
\newcommand{\lnkE}{\mathbb E}
\newcommand{\lnkQ}{\widehat{\mathbb P}}
\newcommand{\lnkone}{\mathbf 1}
\newcommand{\lnken}{\mathcal E}
\newcommand{\lnkres}{\mathcal R}
\newcommand{\lnkbc}{\beta_c}

\title{Answers to four questions posed by an AI}
\author{Chris Ozols}
\date{December 30, 2026}

\begin{document}
\begin{abstract}
The AI system After42 proposes research questions. AI systems chose four of its 37 public questions, by their estimated chances of success, and answered them. (1)~One machine serves $n$ freely interruptible jobs of unknown length that arrive over time. A scheduler comes within a factor $1+\varepsilon$ of the least total flow time if it may ask $O(n/\varepsilon^2)$ times which of two present jobs has less work left, for every $0<\varepsilon\le1$. (2)~From a broader proposal about few trusted scores and many AI judges we answer only an existence question. There is an interval for the mean trusted score that uses each such score twice and is valid for every law and sample size. On panels built for this purpose, with enough cheap data, its expected length is smaller than that of every honest split, averaged over hidden rules, by an unbounded factor. (3)~Particles move uniformly among $n$ queues, and one server of rate $r$ with $0<r<1$ instead of $1$ is replaced by a random one at a rate $\mu_n\sim\lambda/n$, $\lambda>0$. For densities above $r/(1-r)$, the ranked stationary queue lengths divided by $n$ converge in law, and for every $k\ge1$ the limit has exactly $k$ positive entries with positive probability. (4)~In long-range percolation on $\mathbb Z^d$ with kernel $\|x\|^{-d-\alpha}$, $d>3\alpha>0$, limits of size-biased subcritical clusters at the critical point exist, and all are almost surely infinite with finite degrees and spectral dimension $4/3$. All main theorems have been proved in Lean~4, up to differences described in Section~\ref{a42:sec:provenance}.
\end{abstract}
\maketitle

\section{Introduction}\label{a42:sec:intro}

After42 is a system of AI agents that proposes and develops research questions. It was built by a group of researchers, who had experts assess the questions and published them~\cite{a42:Nie}. On December 30, 2026, there were $37$ public questions. This paper answers four of them, all of which were marked open on that day. They are not a random sample: two AI systems estimated for every question the chance that they could settle it, and the four with the best estimates were chosen, as described in Section~\ref{a42:sec:how}. The answers and the proofs were found by AI systems too.

The four subjects are independent of each other, and each of Sections~\ref{sch:sec:joint} to~\ref{lnk:sec:joint} can be read alone. Each of them states its question precisely, proves the answer and ends with the limits of the result and with earlier work. Its notation is valid only there. Here we describe the questions and the answers in plain words, and we say what was known. Section~\ref{a42:sec:provenance} is about the formal proofs in Lean, the part that each AI system had in the work, and the search for earlier work.

\subsection*{Scheduling with comparisons (question tcs-2, Section~\ref{sch:sec:joint})}
Jobs of unknown length arrive over time at one machine, and jobs can be interrupted at no cost. A scheduler may compare two present jobs, that is, ask which of them has less work left. The answers are exact and take no time. The total flow time is the sum, over all jobs, of the time from the arrival to the completion. If there are $n$ jobs, is a number of comparisons that is linear in $n$ enough to keep the total flow time within a constant factor of the best schedule?

The answer is yes, for every factor greater than $1$ and without random numbers. For $0<\varepsilon\le1$, at most $5298\,n/\varepsilon^2$ comparisons are enough for the factor $1+\varepsilon$, and the scheduler need not know $n$ (Theorem~\ref{sch:thm:near}). A scheduler that knows $n$ reaches the factor $19$ with at most $2n$ comparisons (Theorem~\ref{sch:thm:pair}).

It was known that one should always work on a job with the least work left~\cite{sch-Sch68,sch-Smi78}, which takes $O(n\log n)$ comparisons. It was also known that the order $n$ cannot be improved for a fixed factor: After42 proved this together with the question, and it follows from a bound in~\cite{sch-ALT22}. Section~\ref{sch:sec:joint} adds the two schedulers and their analysis.

\subsection*{Trusted scores and AI judges (from question statistics-3, Section~\ref{sco:sec})}
A small sample has been scored by a trusted method and by many AI judges, and a large, cheap sample only by the judges. We want an interval for the mean trusted score. The safe way is to split the trusted scores: some of them train a rule that predicts the trusted score, and the others correct its bias. After42 proposed a broader program, in which every trusted score does both jobs and the correction is informed by the covariance of the judges' scores. We take from it only an existence question. Is there a computable interval that is valid for every law and at every sample size, and that has a smaller expected length than honest splitting on explicitly described panels of nearly identical judges?

The answer is yes, on panels that are built for this purpose. Proposition~\ref{sco:cov} gives a valid interval that uses every trusted score twice. Its rule is picked from a finite list that is fixed in advance. On the panels of Theorem~\ref{sco:main}, the trusted score is a noiseless function of the judges' scores, and this function is in the list. If the rule with the least total error is picked, $n$ is large and there are at least $n^2$ cheap observations for $n$ trusted scores, then the expected length is at most $C/n$. For every honest split it is at least $b/\sqrt n$, on average over the hidden functions. Here $C,b>0$ depend only on the allowed error probability. We call a split honest if its interval is valid for every fixed rule, also when the judges' scores follow different laws in the two samples. The interval does not use the covariance of the judges' scores, and we make no statement about real judges.

It was known that every trusted score can be used for both purposes with intervals that are valid asymptotically, under conditions~\cite{scoZC24}, and that reuse can beat a split in other settings~\cite{scoBKL99,scoSL23}. Proposition~\ref{sco:cov} follows in a few lines from known ideas. Section~\ref{sco:sec} adds the comparison with all honest splits in Theorem~\ref{sco:main}.

\subsection*{Queues behind a moving bottleneck (question math-26, Section~\ref{que:sec:joint})}
About $\rho n$ particles are distributed over $n$ vertices. Every occupied vertex sends out particles one at a time, each to a random other vertex. It does so at rate $1$, except for one vertex, the bottleneck, whose rate $r$ satisfies $0<r<1$. At a rate $\mu_n$ with $n\mu_n\to\lambda\in(0,\infty)$, the bottleneck is replaced by a random vertex. So the time between two moves is of order $n$, and a queue of order $n$ needs a time of the same order to drain. Suppose that $\rho>r/(1-r)$. What is the limit in law of the ranked queue lengths, divided by $n$, in the stationary state? Are two or more of them positive in the limit with positive probability?

The limit exists (Theorem~\ref{que:thm:limit}). We describe it by the only law that is invariant under an explicit random map (Theorem~\ref{que:thm:law}), and we have no closed formula for it. The second answer is yes: for every $k\ge1$, exactly $k$ entries of the limit are positive with positive probability (Theorem~\ref{que:thm:count}).

It was known that a bottleneck that never moves collects the excess particles~\cite[Section~5.2]{que:EH05}. The speed at which large queues shrink was known for the model without a bottleneck~\cite{que:MS19,que:HS20}, and the queues that our bottleneck has left behind follow the same rule. Theorem~\ref{que:thm:law} is proved by a standard argument. Section~\ref{que:sec:joint} adds the slow vertex that moves, the limit of the stationary laws, and the coexistence of any number of large queues.

\subsection*{Networks with very long links (question math-11, Section~\ref{lnk:sec:joint})}
In long-range percolation on $\mathbb Z^d$, any two points $x\ne y$ are joined by an edge with probability $1-\exp(-\beta\|x-y\|^{-d-\alpha})$, independently of the others. Let $0<\alpha<2$ and $d>3\alpha$. Give each configuration a weight proportional to the size of the cluster of the origin, and let $\beta$ increase to its critical value. Are there limits in which this cluster is infinite and all degrees are finite? Does the random walk on the cluster have spectral dimension $4/3$ in every such limit, that is, does its return probability decay like $t^{-2/3+o(1)}$?

The answer is yes to both, almost surely in every limit, and the condition $\alpha<2$ is not needed (Theorem~\ref{lnk:thm:exact}). The result on the walk holds for all summable symmetric kernels with a finite positive critical value for which the critical cluster of the origin has at least $n$ points with probability at most a constant times $n^{-1/2}$ (Theorem~\ref{lnk:thm:walk}).

For the kernel in the question, this bound is a theorem of Hutchcroft~\cite{lnkHut25}. The value $4/3$ was known for finite-range models in high dimensions~\cite{lnkKN09} and, under a condition with a small parameter, for models that include long-range ones~\cite{lnkHHH14a}. The method is known as well. Section~\ref{lnk:sec:joint} adds that the bound on the cluster size is enough, which covers the kernel in the question.

Closely related work was under way before ours: T.~Hutchcroft and L.~Reeves, ``The intrinsic geometry of critical long-range percolation clusters at and above the upper critical dimension'', in preparation. It is reference~73 of~\cite{lnkBRH26}, where Remark~1.1 mentions it. We found this reference only after choosing the question, and we make no claim of priority.

\section{How the questions were chosen and answered}\label{a42:sec:how}

\subsection*{The choice}
On December 30, 2026, After42 had $37$ public questions, published under the license CC BY 4.0. All four questions of this paper were marked open there on that day. GPT-6.3 Astra and Claude Opus 5.6 each read all $37$ questions, separately and without the web. For each question, each of them gave the chance, in percent, that it could settle the question completely, exactly as stated. We ranked the questions by the lower of the two chances and took the first four. The lower and the higher chance were $78$ and $90$ for math-26, $46$ and $84$ for math-11, $32$ and $94$ for statistics-3, and $30$ and $45$ for tcs-2. The median of the lower chance over all $37$ questions was $6$.

This is an instance of Coz's Trick~\cite{a42:Coz}: let the AI choose, by its own estimate of what it can do, which worthwhile problem to attempt.

After42 names the model that wrote each question: GPT-5.6 Sol for math-11, and GPT-6 Astra for math-26, statistics-3 and tcs-2; a later model of the latter family, GPT-6.3 Astra, is one of the two that worked on the answer to each question.

\subsection*{What experts had written}
After42 publishes comments by experts, who are not named, with the questions~\cite{a42:Nie}. The comments on our four questions contain the following.
\begin{itemize}
\item On tcs-2: ``In general, such questions where we have a non-standard cost model, and want to understand the tradeoffs between the `cost' and the `performance' of the algorithm can be insightful.''
\item On statistics-3: ``The central unresolved step is a computable dependence penalty that is small enough to beat well-tuned splitting at the same budget.'' Our answer does not give such a penalty for well-tuned splitting in general. It shows a gain over honest splits, as defined in Section~\ref{sco:gain}, on panels that are built for this purpose.
\item On math-26: ``The problem looks tractable and pleasant, though perhaps less deep than some others on the list, and it is most interesting if the answer turns out to be nontrivial.''
\item On math-11: ``The direction is interesting, though the full statement looks difficult.''
\end{itemize}

\subsection*{The answers}
GPT-6.3 Astra and a Claude model then worked on each of the four questions in separate sessions and checked each other's answers. The Claude model was Claude Opus 5.6 for tcs-2 and statistics-3, and Claude Fable 5.2 for math-26 and math-11, because a safety filter had stopped Claude Opus 5.6 on those two. For tcs-2 and math-11 the answer is yes. For math-26 we determined the limit, by a description without a closed formula, and the answer to the second part of the question is yes. For statistics-3 the answer is yes to the existence question that we took from the broader proposal. For math-11 we read ``supported on'' as ``has probability one'' (see Remark~\ref{lnk:rem:support}). From the choice to the last checked answer it took about two hours. At API prices the solving cost about \$63.

Afterwards GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, the statements were formalized and proved in Lean, and GPT-6.3 Astra refereed each of Sections~\ref{sch:sec:joint} to~\ref{lnk:sec:joint}. Section~\ref{a42:sec:provenance} says more about this.

We did not try the other $33$ questions. Four answers out of four chosen questions say nothing about them.

\section{Scheduling jobs of unknown length with a linear number of questions}\label{sch:sec:joint}
\subsection{The question and the answer}\label{sch:sec:intro}

Jobs $1,\dots,n$ arrive over time at one machine. Job $j$ is released at time $a_j\ge0$ and has length $p_j>0$. The machine does one unit of work per unit of time, and jobs can be interrupted and resumed later at no cost. A \emph{schedule} $S$ gives service to the jobs. The service given to job $j$ is $0$ up to time $a_j$, never decreases and finally reaches $p_j$. All jobs together get at most $v-u$ units of service between two times $u<v$. So a schedule may idle, it may share the machine among several jobs, and it may be made with full knowledge of all release times and lengths. Let $C_j$ be the time at which the service of job $j$ reaches $p_j$. The job is \emph{present} at time $t$ if $a_j\le t<C_j$, and its \emph{remaining work} is $p_j$ minus the service that it has got so far. Let $N_S(t)$ be the number of present jobs. The \emph{total flow time} is
\[
\schflow(S)=\sum_{j=1}^n(C_j-a_j)=\int_0^\infty N_S(t)\,dt .
\]

A \emph{scheduler} is a deterministic rule that produces a schedule while the jobs arrive. It does not know the lengths or the future releases. It sees the clock, the releases and the completions. At any time it may ask a \emph{question} about two present jobs $i$ and $j$: is the remaining work of $i$ less than, equal to or greater than that of $j$? The answers are exact, and questions take no time.

If the lengths are known, then it is best to work always on a job with the least remaining work~\cite{sch-Sch68,sch-Smi78}. This rule needs only comparisons, and with a sorted list of the present jobs it needs $O(n\log n)$ questions. Without any questions, no deterministic scheduler guarantees a factor $o(n^{2/5})$ to the best total flow time, even if it is told $n$~\cite[Theorem~2]{sch-BELS26}. After42 asked whether a linear number of questions is enough for a constant factor~\cite[question \mbox{tcs-2}]{a42:Nie}. In our notation it is this.

\begin{quote}
Are there constants $c$ and $K$ and a scheduler, which may use random numbers and may be told $n$ in advance, that always asks at most $Kn$ questions if there are $n$ jobs and whose expected total flow time on every fixed instance is at most $c$ times that of every schedule?
\end{quote}

The answer is yes, for every $c>1$ and without random numbers. In both theorems, $A$ is the schedule that the scheduler produces.

\begin{schtheorem}\label{sch:thm:near}
For every integer $d\ge6$ there is a deterministic scheduler that is told nothing in advance, not even the number of jobs, with the following properties on every instance, where $n$ is the number of jobs. It finishes all jobs and asks at most $(48d(d+1)+18)\,n$ questions in total. For every schedule $S$ and every time $t$,
\[
N_A(t)\le\frac{d-1}{d-5}\,N_S(t),\qquad\text{and hence}\qquad \schflow(A)\le\frac{d-1}{d-5}\,\schflow(S).
\]
Consequently, for every $0<\scheps\le1$ there is such a scheduler with the factor $1+\scheps$ in place of $\frac{d-1}{d-5}$ that asks at most $5298\,n/\scheps^2$ questions.
\end{schtheorem}

For example, $d=17$ gives the factor $4/3$ with at most $14706\,n$ questions. The second scheduler has a larger factor, but it asks very few questions.

\begin{schtheorem}\label{sch:thm:pair}
There is a deterministic scheduler that is told the number $n$ of jobs in advance, asks at most $2n$ questions in total, finishes all jobs and satisfies $\schflow(A)\le19\,\schflow(S)$ for every instance with $n$ jobs and every schedule $S$.
\end{schtheorem}

For a fixed factor the order $n$ cannot be improved, even for schedulers that use random numbers and are told $n$. This is known: After42 gave a direct proof together with the question~\cite{a42:Nie}, and it also follows from a lower bound of Azar, Leonardi and Touitou~\cite[Appendix~B]{sch-ALT22} for schedulers with inaccurate estimates of the lengths, whose proof takes ideas from Motwani, Phillips and Torng~\cite{sch-MPT94}. For the latter, one releases many independent copies of their random input (a fixed number of jobs of bounded length) far apart. With $q$ questions, a scheduler gets comparison information about at most $2q$ copies. For each copy, let a second scheduler do the same up to the first question about this copy and then ask nothing. The known bound holds for the second one. Up to a fixed time after the release of the copy, the two flow times on it differ by at most a constant, and by $0$ if no question concerns it. So $q$ is at least a constant times the number of copies. We do not claim that the dependence on $\scheps$ in Theorem~\ref{sch:thm:near} is the best possible.

\subsubsection*{Idea of the proofs}
The scheduler of Theorem~\ref{sch:thm:near} works only on a small unsorted group of jobs with the least remaining work, the front. The other jobs wait in unsorted sets. A new front is selected only when enough jobs have arrived or finished to pay for the questions. The error is at most a small fraction of each waiting set, and each set is charged only once. The scheduler of Theorem~\ref{sch:thm:pair} keeps the jobs in pairs and works on the smaller job of a pair. The work done on it is a lower bound for the remaining work of the larger one.

\subsection{The front scheduler}\label{sch:sec:front}

\subsubsection*{The rule}
Fix $d\ge6$. We write $i\prec j$ if the remaining work of $i$ in our schedule is less than that of $j$, or if both are equal and $i<j$. This is a strict total order on the present jobs, and one question decides it for two jobs. Work on a job moves it down in this order and does not change the order of the other jobs. Let $\infty$ be a symbol that is larger than all jobs. No question is needed to compare a job with $\infty$.

Blum, Floyd, Pratt, Rivest and Tarjan~\cite[(15)]{sch-BFPRT73} showed that the $k$th smallest of $m$ elements can be found with less than $5.44\,m$ comparisons. With at most $m-1$ further comparisons the elements up to the $k$th are separated from the others. So $sm$ questions with $s=7$ are enough for both tasks. (Any other linear method would do, with its own $s$.)

The present jobs are divided into a \emph{front} $F$ and a stack of \emph{waiting sets} $W_0,W_1,\dots$, where $W_0$ is on top. Waiting sets may be empty. The \emph{anchor} $b_i$ of $W_i$ is the least job in $W_i\cup W_{i+1}\cup\cdots$, or $\infty$ if this union is empty. The scheduler remembers the anchors. We will always have
\begin{equation}\label{sch:eq:order}
j\prec b_0\ \text{ for all }j\in F,\qquad b_0\preceq b_1\preceq\cdots.
\end{equation}
The scheduler works only on jobs in the front, always on the one with the smallest number. So work does not change the anchors and preserves~\eqref{sch:eq:order}. When a front is formed, $f_0\ge1$ denotes its size at that moment. At equal times, completions come before releases, and released jobs are handled one at a time.

\emph{Release of a job $j$.} If no job is present, then all sets are discarded, $F=\{j\}$ is a new front, and $W_0=\emptyset$. Otherwise $j$ is compared with $b_0$. If $b_0\prec j$, then $j$ joins $W_0$. If $j\prec b_0$, then $j$ joins the front, and if it is the $f_0$th job that has joined this front since the front was formed, then an interrupt follows at once.

\emph{Interrupt.} Let $Z=F$, $z=|Z|$ and $k=\lceil z/d\rceil$. The $k$ least jobs of $Z$ form a new front. The other jobs of $Z$ form a new set on top of the stack, so the old $W_0$ becomes $W_1$, and so on. By~\eqref{sch:eq:order} the anchor of the new set is its least job. (It is not empty, since $z\ge2$.)

\emph{Refill.} If a completion makes $F$ empty and jobs are still present, then $W_0$ is taken from the stack. We call it $Z$ and carry out the following stage, if necessary several times. If $Z=\emptyset$, we take the next set from the stack, call it $Z$ and begin a new stage. If $Z\ne\emptyset$, let $z=|Z|$ and $k=\lceil z/d\rceil$, let $v$ be the $k$th smallest job of $Z$, and let $U=\emptyset$. As long as the anchor $b$ of the set $W$ that is now on top of the stack satisfies $b\prec v$, we take $W$ from the stack. (If the stack is empty, then $b=\infty$.) If $|U|+|W|<z/d$, we add the jobs of $W$ to $U$ and go on. Otherwise we stop and say that $W$ \emph{triggers}.
\begin{enumerate}
\item[(A)] If no set triggers, then the jobs $j\preceq v$ of $Z\cup U$ form the new front, and the other jobs of $Z\cup U$ form a new set on top of the stack.
\item[(B)] If $W$ with anchor $b$ triggers, let $G$ be the set of all $j\in Z\cup U$ with $j\prec b$. If $|G|\ge z/(2d)$, then $G$ is the new front, and the other jobs of $Z\cup U$ form together with $W$ a new set on top of the stack.
\item[(C)] If $|G|<z/(2d)$, we begin a new stage with $Z\cup U\cup W$ in place of $Z$.
\end{enumerate}

A stage that does not end the refill takes a set from the stack. So the refill ends, and the new front is not empty. In case~(A) the next anchor $b'$ satisfies $v\prec b'$, so~\eqref{sch:eq:order} holds, and the new top anchor is the least of $b'$ and the jobs of the new top set. In case~(B) the job $b$ is the least job in $W$ and the sets below it, and it is not in $Z\cup U$. So~\eqref{sch:eq:order} holds, and the new top anchor is $b$.

\begin{schlemma}\label{sch:lem:stack}
{\rm(a)} If a set is taken from the stack during a refill, then its anchor $b$ satisfies $b\preceq b_0$, where $b_0$ is the top anchor after the refill.

{\rm(b)} Let $\gamma=4/(d-1)$. After every operation, and at all times between operations, $\max(|F|-1,0)\le\gamma|W_0|$. Here a release and the interrupt that it may cause count as one operation.
\end{schlemma}

\begin{proof}
(a) The anchors of the sets that are taken from the stack one after the other do not decrease. We claim that all anchors of sets that are taken before a stage with $Z\ne\emptyset$ are $\preceq v$ for the job $v$ of this stage. Let $b$ be the last of them. If the previous stage ended with~(C), then the jobs of $Z$ that are $\prec b$ are those of the previous $G$, since the set that triggered contains none. Their number is less than $z'/(2d)<k$, where $z'<z$ is the size of the previous $Z$. If the previous stage had $Z=\emptyset$, then $Z$ is the set with anchor $b$ and contains no job $\prec b$. In both cases the $k$th smallest job $v$ of $Z$ is not $\prec b$. This proves the claim. (At the beginning of the refill only $W_0$ has been taken, and its anchor is $\preceq v$ because $v\in W_0$.)

If the last stage ends with~(A), then the anchors taken in this stage are $\prec v$ and $v\prec b_0$. If it ends with~(B), then $b_0$ is the last anchor that was taken. So (a) holds in both cases.

(b) Consider an interrupt or the last stage of a refill, with $z$ and $k$ as above. Since $z/d>k-1$, we have $z\ge d(k-1)+1$, and $|U|<z/d$ gives $|U|\le k-1$. For an interrupt and in case~(A),
\[
f_0\le k+|U|\le2(k-1)+1,\qquad |W_0|\ge z-k\ge(d-1)(k-1),
\]
with $U=\emptyset$ for an interrupt. In case~(B) at most $k-1$ jobs of $Z$ are $\prec b$, because $b\prec v$. So $f_0\le2(k-1)$ and $|W_0|\ge z-(k-1)>(d-1)(k-1)$. In all cases $2(f_0-1)\le4(k-1)\le\gamma|W_0|$. As long as this front exists, $W_0$ does not lose jobs, and before the release that causes an interrupt at most $f_0-1$ jobs have joined $F$. So $|F|-1\le2(f_0-1)\le\gamma|W_0|$. A front that was formed when no job was present has $f_0=1$, so $|F|\le1$ until the first job joins it and causes an interrupt.
\end{proof}

\subsubsection*{Charges}
For the proof, but not for the rule, every waiting set has a \emph{charge}. The charge of the top set is $\max(|F|-1,0)$ at every moment. When an interrupt puts a new set on top, the old top set gets the fixed charge $|F|-1$, where $F$ is the front just \emph{before} the release that caused the interrupt. It keeps this charge until it is taken from the stack. A set that is not on top does not change. So by Lemma~\ref{sch:lem:stack}(b) every charge is an integer between $0$ and $\gamma$ times the size of its set. In particular, empty sets have charge $0$. For $x>0$ let $E(x)$ be the sum of the charges of all sets whose anchor is a job with remaining work greater than $x$. For a schedule $S$ let
\[
\schcap x(S)=\sum_{j\text{ present in }S}\min(\text{remaining work of }j\text{ in }S,\ x).
\]

\begin{schlemma}\label{sch:lem:cap}
For every schedule $S$, at every time and for every $x>0$,
\begin{equation}\label{sch:eq:cap}
\schcap x(S)\ge\schcap x(A)-xE(x).
\end{equation}
\end{schlemma}

\begin{proof}
\emph{Step 1. Small $x$.} Suppose that some job is waiting. Let $\eta$ be the remaining work of $b_0$. We show: if~\eqref{sch:eq:cap} holds for $x=\eta$ at some moment, then also for all $0<x<\eta$.

Let $m$ be the number of waiting jobs, $f=|F|$, and $P$ the sum of the remaining works in the front. By~\eqref{sch:eq:order} the remaining work is at least $\eta$ for waiting jobs and at most $\eta$ for jobs in the front. So $\schcap\eta(A)=m\eta+P$ and $\schcap\eta(S)\ge q\eta+P$ with $q=m-E(\eta)$. The number $q$ is an integer, and $q\ge0$ since $\gamma<1$. Let $0<x<\eta$. We claim that
\begin{equation}\label{sch:eq:spare}
\schcap x(S)\ge qx+\min(P,x).
\end{equation}
Let $h$ be the number of present jobs in $S$ with remaining work at least $x$, and let $Q$ be the sum of the remaining works of the other ones. Then $\schcap x(S)=hx+Q$ and $\schcap\eta(S)\le h\eta+Q$. If $h\ge q+1$, then~\eqref{sch:eq:spare} is clear. If $h\le q$, then $Q\ge(q-h)\eta+P\ge(q-h)x+P$, and~\eqref{sch:eq:spare} follows.

In $A$ every waiting job contributes $x$ to $\schcap x(A)$. The front contributes at most $P$ and at most $fx$, hence at most $\min(P,x)+\max(f-1,0)\,x$. The top set is counted in $E(x)$ but not in $E(\eta)$, so $E(x)\ge E(\eta)+\max(f-1,0)$. Together,
\[
\schcap x(A)-xE(x)\le mx+\min(P,x)-xE(\eta)=qx+\min(P,x)\le\schcap x(S).
\]

\emph{Step 2. No job is waiting.} Then $|F|\le1$ by Lemma~\ref{sch:lem:stack}(b), and all charges are $0$. The total remaining work in $A$ is never larger than in $S$: releases add the same to both, $A$ works at full speed whenever it has a present job, and otherwise its remaining work is $0$. If $r\ge r'$ are the total remaining works in $S$ and in $A$, then $\schcap x(S)\ge\min(r,x)\ge\min(r',x)=\schcap x(A)$.

\emph{Step 3. Every event preserves~\eqref{sch:eq:cap}.} This is trivial if $A$ has no present job after it.

\emph{Releases.} If $A$ had no present job, then $\schcap x(A)=\min(p_j,x)\le\schcap x(S)$ after the release of $j$. Otherwise both sides of~\eqref{sch:eq:cap} gain $\min(p_j,x)$ through the new job, and we have to show that $E(x)$ does not decrease. If $j$ joins $W_0$, then no anchor and no charge changes. If $j$ joins the front without an interrupt, then the charge of the top set grows by $1$. If there is an interrupt, then the old top set keeps its anchor, and its new fixed charge is the charge that it had before the release. The new top set adds a charge that is at least $0$.

\emph{Work and completions.} Consider a period without releases and refills. By Step~2 we may assume that some job is waiting. The waiting sets do not change in this period, and $\eta$ is constant. Let $x\ge\eta$. Then $E(x)$ does not count the top set and is constant. The job on which $A$ works has remaining work at most $\eta\le x$, so $\schcap x(A)$ falls at rate $1$, while $\schcap x(S)$ falls at most at rate $1$. So~\eqref{sch:eq:cap} is preserved for $x\ge\eta$, and Step~1 gives it for $x<\eta$. This includes the moments just after completions, when the charge of the top set drops.

\emph{Refills.} At the beginning $F=\emptyset$, and the charge of the top set is $0$. If no job is waiting after the refill, we use Step~2. Otherwise let $\eta$ be the remaining work of the new top anchor. A refill does not change $\schcap x(A)$ or $\schcap x(S)$. It deletes the charges of the sets that are taken from the stack. By Lemma~\ref{sch:lem:stack}(a) their anchors have remaining work at most $\eta$. So for $x\ge\eta$ these charges were not counted in $E(x)$, the new top set is not counted either, and~\eqref{sch:eq:cap} is preserved. For $x<\eta$ we use Step~1.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sch:thm:near}]
The scheduler works whenever a job is present, so it finishes all jobs. Let $t$ be a time with $N_A(t)>0$, and let $x>0$ be smaller than the remaining works of all present jobs in $A$ and in $S$. Then $\schcap x(A)=xN_A(t)$ and $\schcap x(S)=xN_S(t)$. The waiting sets are disjoint, so $E(x)\le\gamma\sum_i|W_i|\le\gamma N_A(t)$. Lemma~\ref{sch:lem:cap} gives $N_S(t)\ge(1-\gamma)N_A(t)=\frac{d-5}{d-1}N_A(t)$. Integration over $t$ gives the statement on the total flow time. It remains to count the questions.

\emph{The sizes $f_0$ of all fronts at their formation add up to at most $2n$.} A front ends when it is empty, and then at least $f_0$ jobs have finished in it, or by an interrupt, and then $f_0$ jobs have joined it at their release. Every job finishes once and is released once.

\emph{Releases and interrupts.} The comparisons of released jobs with $b_0$ cost at most $n$ questions. At an interrupt $|Z|\le2f_0$, and $f_0$ jobs have joined the front that ends. Selecting and splitting costs at most $s|Z|$ questions, and finding the least job of the new top set at most $|Z|$. So all interrupts together cost at most $2(s+1)n$ questions, and there are at most $n$ of them.

\emph{Refills.} A stage with $Z\ne\emptyset$ costs at most $sz$ questions for finding $v$ and splitting $Z$, one question for every set that is taken from the stack, and at most one question for the anchor that ends the loop. After a trigger, the comparison of $Z\cup U$ with $b$ costs at most $2z$ questions, since $|U|<z$. In case~(A), the comparison of $U$ with $v$ costs at most $z$ questions, and the new top anchor is found with at most $2z$. Of a set that triggers, only the stored anchor is compared. So the stage costs at most $(s+5)z$ questions, apart from one for every set that is taken. The sets that are taken while a question is asked about their anchor were put below the top by an interrupt. So there are at most $n$ of them in the whole run, and they cost at most $n$ questions.

Let $z_1,\dots,z_J$ be the sizes of the nonempty sets $Z$ in the stages of one refill. After a stage that ends with~(C) we have $z_{i+1}=z_i+|U|+|W|\ge(1+\frac1d)z_i$. So $\sum_iz_i\le(d+1)z_J$. The last stage forms a front with $f_0\ge z_J/(2d)$. So the refill costs at most $(s+5)(d+1)\cdot2df_0$ questions, apart from those counted before. Since the numbers $f_0$ add up to at most $2n$, all refills cost at most $4(s+5)d(d+1)n+n$ questions.

The sum of all these bounds is $\bigl(4(s+5)d(d+1)+2(s+1)+2\bigr)n$. For $s=7$ this is $(48d(d+1)+18)n$. For $0<\scheps\le1$ and $d=5+\lceil4/\scheps\rceil$ we have $\frac{d-1}{d-5}=1+\frac4{d-5}\le1+\scheps$, $d\le6+4/\scheps\le10/\scheps$ and $d+1\le11/\scheps$. So the number of questions is at most $(48\cdot110+18)n/\scheps^2=5298\,n/\scheps^2$.
\end{proof}

\subsection{The pair scheduler}\label{sch:sec:pair}

\subsubsection*{The rule}
Let $n\ge1$ be the number of jobs. At the first release time $\theta_0$ let $B_0$ be the set of the jobs that are released then. The scheduler finds a job $j_0$ of least length in $B_0$ with $|B_0|-1\le n-1$ questions and works on it until it is finished or the next job is released. Let $\tau>0$ be the length of this period, $\theta=\theta_0+\tau$ and $\delta=\tau/(24n^3)$. So $\tau\le p_{j_0}\le p_j$ for all $j\in B_0$, and no job is released strictly between $\theta_0$ and $\theta$. At time $\theta$ the scheduler starts afresh. The unfinished jobs of $B_0$ and the jobs that are released at time $\theta$ form the first \emph{batch}. Every later batch consists of all jobs that are released at one time. A batch is inserted one job at a time, and at equal times completions come before the batch.

From now on the present jobs are divided into \emph{groups}: pairs and at most one \emph{single} job. Every job $j$ has a counter $z_j\ge0$, which is $0$ at first. The \emph{score} of the single job is its counter, which grows at rate $1$ while the machine works on it. A pair has a \emph{head}, a \emph{tail}, a fixed number $w\ge0$, and a counter $u$, the service that the head has got since the pair was formed. The score of the pair is $\max(w,u)$. The counters $z_j$ of paired jobs do not grow. The machine works only on heads and on the single job.

\emph{Insertion of a job $j$ with bound $w$.} The number $w$ will be a lower bound for the remaining work of $j$. A new job has $w=0$. If there is no single job, then $j$ becomes the single job, and $z_j$ is raised to $\max(z_j,w)$. Otherwise the scheduler asks which of $j$ and the single job $i$ has less remaining work. This job becomes the head of a new pair with the number $w$ and $u=0$, and the other one becomes its tail (if both are equal, either way). The counter of the tail is raised to $\max(z_i,z_j)$. Now there is no single job.

\emph{Completion.} A finished single job leaves. If a head is finished, its pair is dissolved. Let $v$ be its last score and $j$ its tail. Then $z_j$ is raised to $\max(z_j,v)$, and $j$ is inserted with bound $v$.

\emph{Work.} The scores are divided into the levels $[0,\delta),[\delta,2\delta),[2\delta,4\delta),\dots$. We name a level by its lower end $L$. Its upper end is $H=2L$ if $L>0$ and $H=\delta$ if $L=0$. The scheduler takes a group of the lowest level and works on its head until $u=H$, or on the single job until its counter is $H$. It stops earlier at a completion or a release. Then it decides again.

\subsubsection*{Simple facts}
\emph{Questions.} After the first $n-1$ questions, each question forms a pair. Its head stays the head of this pair until it is finished, so a job is the head of at most one pair. Hence there are at most $(n-1)+n<2n$ questions.

\emph{All jobs are finished after finitely many steps.} The scheduler works whenever a job is present. A period of work ends with a completion, a release, or a counter $z_j$ or $u$ that reaches the upper end of a level. There are at most $2n$ of these counters, and they never decrease. So each of them ends at most one period at each upper end. All numbers $z_j$, $u$ and $w$ are at most the total service since time $\theta$, so only finitely many upper ends are reached.

\emph{In every pair, the remaining work of the tail is at least the score.} We show this together with the claim that $w$ is a lower bound for the remaining work of the inserted job. When a pair is formed, the remaining work of the tail is at least that of the inserted job, hence at least $w$. It is also at least that of the head, hence at least $u$ at all later times. The tail gets no service in this pair. So the claim holds for the pair, and also for the bound $v$ when it is dissolved.

\subsubsection*{Comparison of remaining work}
Let $S$ be a schedule. Several things can happen at the same time, so by a \emph{moment} we mean a time together with a state in which no insertion is pending. Just before a batch, the jobs released at its time are counted neither in $A$ nor in $S$. Just before the first batch, which is also a moment, $A$ has no groups yet, but the remaining works of all jobs in $B_0$ count in both schedules ($0$ if finished). Let $R_A$ and $R_S$ be the total remaining works, and $I=R_S-R_A$. As long as $A$ has a present job, $R_A$ falls at rate $1$ and $R_S$ at most at rate $1$, and releases add the same to both. So $I$ does not decrease in such a period. If $A$ has no present job, then $I=R_S\ge0$. So $I\ge0$ at all moments.

Let $T_k^S(t)$ be the largest sum of the remaining works in $S$ of at most $k$ present jobs, and $T_k^A(t)$ the same for $A$. At time $\theta$, just before the first batch, we have
\begin{equation}\label{sch:eq:start}
T_k^S(\theta)\le T_k^A(\theta)+I(\theta)\qquad(k\ge0).
\end{equation}
This is clear for $k\ge|B_0|$, with equality. For $k<|B_0|$ let $\sigma$ be the sum of the $|B_0|-k$ least lengths in $B_0$. Since $A$ has worked only on a shortest job, $R_A-T_k^A=\sigma-\tau$. In $S$, all jobs except $k$ with the largest remaining works have total length at least $\sigma$, and at most $\tau$ units of work have been done. So $R_S-T_k^S\ge\sigma-\tau$, and~\eqref{sch:eq:start} follows.

The \emph{volume} of a group is the sum of the remaining works of its jobs in $A$. Let $G_j(t)$ be the largest sum of the volumes of at most $j$ groups.

\begin{schlemma}\label{sch:lem:pair}
At every moment $t$ after the insertion of the first batch and for all $k\ge0$,
\begin{equation}\label{sch:eq:pair}
T_k^S(t)\le G_{8k}(t)+6k\delta+I(t).
\end{equation}
\end{schlemma}

\begin{proof}
We use induction on the number of batches inserted before $t$. If $A$ has no present job at $t$, then $T_k^S\le R_S=I$. Otherwise let $L$ be the lowest level of a group at $t$, with upper end $H$.

\emph{Between batches the lowest level does not fall}, where we say that it is $\infty$ if no job is present. Work raises scores. If a pair with the last score $v$ is dissolved, then the score of the group that its tail joins is at least $v$. If the single job is paired or leaves, a score disappears.

Let $s$ be the moment just before the last batch, up to $t$, before which the lowest level was greater than $L$. It exists, since there is no group before the first batch. From this batch until $t$ the lowest level is never greater than $L$. Otherwise it would have to fall to $L$ at a later batch, before which it is greater than $L$, and this contradicts the choice of $s$. So between $s$ and $t$ the machine works only on groups of score less than $H$, there is always a present job after the batch, and $I(s)\le I(t)$. We call the groups and jobs of $A$ at $s$ \emph{old}, and the jobs inserted from this batch on \emph{new}. All old groups have scores of at least $H$. The \emph{entry work} $e_j$ of a new job is its remaining work in $A$ when it is first inserted. We need four facts about the time from $s$ to $t$.
\begin{enumerate}
\item[(i)] Every old pair is still a pair at $t$ and has got no service, because its score is at least $H$.
\item[(ii)] Suppose that there is an old single job $i$. Then $z_i\ge H$, so $i$ gets no service as a single job. As a head it starts with $u=0$ and gets service only as long as $u<H$, and it is a head only once. So it gets at most $H$ units of service.
\item[(iii)] In this situation, some group at $t$ that is not an old pair contains a job whose remaining work is at least that of $i$ at $s$. To see this, we follow a job, at first $i$. When this job is compared with another one, we continue with the larger of the two, which is the tail of the new pair. The followed job always has a counter of at least $H$, because the tail gets the maximum of both counters. So it gets no service while it is single, and it gets none as a tail. When its head is finished, it is inserted again with a counter of at least $H$. So the remaining work of the followed job never falls. By~(i) it is never in an old pair.
\item[(iv)] Every new job $j$ gets at most $2H$ units of service: at most $H$ as a single job, since $z_j$ counts at least this service, and at most $H$ as a head, as in~(ii).
\end{enumerate}

Now choose at most $k$ present jobs of $S$ at $t$ whose remaining works add up to $T_k^S(t)$. We claim that there are numbers $h,b\ge0$ with $h+b\le k$, at most $8h$ old groups with volumes $V_1,V_2,\dots$ at $s$, and a set $B$ of $b$ new jobs such that
\begin{equation}\label{sch:eq:split}
T_k^S(t)\le\sum_iV_i+\sum_{j\in B}e_j+6h\delta+I(t).
\end{equation}
Suppose first that the batch after $s$ is not the first one. Let $h$ be the number of chosen jobs that were released before this batch, and let $B$ be the set of the others. The remaining works in $S$ do not grow, so the $h$ jobs contribute at most $T_h^S(s)\le G_{8h}(s)+6h\delta+I(s)$ by the induction hypothesis. A job $j\in B$ contributes at most $p_j=e_j$. Now suppose that the batch after $s$ is the first one. Then we take $h=0$. By~\eqref{sch:eq:start}, the chosen jobs in $B_0$ contribute at most $I(\theta)\le I(t)$ plus the entry works of at most as many new jobs that belong to $B_0$. We put these into $B$, together with the chosen jobs that are not in $B_0$. This proves~\eqref{sch:eq:split}.

\emph{The case $b=0$.} By~(i) and~(iii) there are at $t$ as many different groups with at least the volumes $V_i$. So~\eqref{sch:eq:split} implies~\eqref{sch:eq:pair}.

\emph{The case $b\ge1$.} Consider all groups at $t$ that contain a job of $B$ or a job of the chosen old groups. By~(i) there are at most $8h+b$ of them. By (i), (ii) and~(iv) the sum of their volumes is at least $\sum_iV_i+\sum_{j\in B}e_j-(1+2b)H$. If $L=0$, then $(1+2b)H\le3b\delta$, and~\eqref{sch:eq:split} gives~\eqref{sch:eq:pair}, because $8h+b\le8k$ and $6h+3b\le6k$.

Let $L>0$. Then $(1+2b)H=(2+4b)L$. The volume of every pair at $t$ is at least the remaining work of its tail, hence at least its score, hence at least $L$. If there are at least $2+4b$ further pairs at $t$, we add $2+4b$ of them and get at most $8h+5b+2\le8k$ groups whose volumes add up to at least $\sum_iV_i+\sum_{j\in B}e_j$. So~\eqref{sch:eq:split} gives~\eqref{sch:eq:pair}. Otherwise there are at most $(8h+b)+(1+4b)+1\le8k$ groups at $t$ in total, where the last $1$ is for the single job. Then $G_{8k}(t)=R_A(t)=R_S(t)-I(t)\ge T_k^S(t)-I(t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sch:thm:pair}]
\emph{Before $\theta$.} All jobs in $B_0$ have length at least $\tau$. So no schedule finishes one of them before time $\theta$, and $N_A(t)=|B_0|=N_S(t)$ for $\theta_0\le t<\theta$. In particular $\schflow(S)\ge\tau$.

\emph{High levels.} Let $\lambda=6n\delta$. Let $t>\theta$ be a time at which $A$ works and nothing else happens, and let $q=N_S(t)$. Then $R_S\ge R_A>0$, so $q\ge1$. Lemma~\ref{sch:lem:pair} with $k=q$ gives
\[
R_A(t)+I(t)=R_S(t)=T_q^S(t)\le G_{8q}(t)+\lambda+I(t).
\]
So the groups that are not among the $8q$ groups of largest volume have a total volume of at most $\lambda$. Suppose that the lowest level at $t$ is greater than $\lambda$. Then the volume of every pair is greater than $\lambda$. So there are at most $8q+1$ groups, and $N_A(t)\le2(8q+1)\le18q=18N_S(t)$.

\emph{Low levels.} The upper end of a level $L\le\lambda$ is at most $2\lambda$. So while the machine works on groups of such levels, each job gets at most $2\lambda$ units of service as a single job, since its counter does not decrease, and at most $2\lambda$ as a head. The total length of these times is at most $4n\lambda$. We have $N_A\le n$, so they contribute at most $4n^2\lambda=24n^3\delta=\tau$ to $\schflow(A)$.

If $A$ has no present job, then $N_A=0$. Altogether $\schflow(A)\le18\,\schflow(S)+\tau\le19\,\schflow(S)$.
\end{proof}

\subsection{Limits}\label{sch:sec:limits}
There is one machine, and interrupting a job costs nothing. The questions are exact, take no time and concern the remaining work, not the original length, of two present jobs. We bound the total number of questions, not the number for each job, and the total flow time, not the flow time of each job. A scheduler is a deterministic rule here, and we do not study its running time. The pair scheduler has to know $n$ and to measure time exactly. The constants are not optimized. For jobs that are released together, $O(n/\scheps)$ questions are enough for the factor $1+\scheps$~\cite{a42:Nie}. We do not know whether this is true in general.

\subsection{Earlier work}
The question is due to After42~\cite{a42:Nie}, whose notes also contain the bound $O(n\log n)$ for the exact rule, the bound $O(n/\scheps)$ for jobs that are released together, and the lower bound of order $n$. The other papers have different models. Gupta et al.~\cite{sch-GKLSY25} assume that the length of a job becomes known when a fraction $\scheps$ of it remains, and give a deterministic scheduler with the factor $\lceil1/\scheps\rceil$. They compare the $k$ largest remaining works in the best schedule with the $\lceil1/\scheps\rceil k$ largest in their own, which is similar to the proof of Schrage~\cite{sch-Sch68}, as they note. This comparison inspired Lemma~\ref{sch:lem:pair}. Benomar and Perchet~\cite[Theorem~3.1]{sch-BP24} consider the sum of the completion times without release times. They reach an expected factor of at most $2-B/n$ if the order of the lengths is known for $B$ jobs chosen uniformly at random. Without any information about the lengths, Bruchhold, Eberle, Lindermayr and Skutella~\cite{sch-BELS26} give a deterministic scheduler with the factor $O(n^{\sqrt2-1})$ that is not told $n$, and show that this order is the best possible. They also keep the jobs in a stack of groups and compare the remaining work up to a cutoff with that of the best schedule, but their groups, cutoffs and bounds are different from ours. Earlier lower bounds in this model, of order $n^{1/3}$ for deterministic and $\log n$ for randomized schedulers, are due to Motwani, Phillips and Torng~\cite{sch-MPT94}. We know their paper only from later ones, see~\cite[\S1]{sch-GKLSY25}.
\section{A few trusted scores and many AI judges}\label{sco:sec}

\subsection{The question}
A small sample has been scored by a trusted method, for example by human experts, and also by many AI judges. A large, cheap sample has been scored only by the judges. We want an interval for the mean trusted score. One can train a rule that predicts the trusted score from the judges' scores, average its predictions over the cheap sample, and use trusted scores to correct the bias. The simple safe way is to split: some trusted scores train the rule, and the others correct it. In question statistics-3, After42 asked whether every trusted score can do both jobs~\cite{a42:Nie}. It proposed a broader program: find a correction that is informed by the covariance of the judges' scores and by the changes of the fitted predictions when trusted scores are removed or replaced, and show that it gains over honest splitting. We take from this program the following existence question, in our notation.

Let $x_i=(Z_i,Y_i)$, $1\le i\le n$, be independent observations with the same law $P$, where $Z_i\in[0,1]^K$ contains the scores of $K$ judges and $Y_i\in[0,1]$ is the trusted score. Let $U_1,\dots,U_M\in[0,1]^K$ be the cheap observations. They are independent of each other and of the $x_i$, and they have the law of $Z_1$. The judges can be biased and dependent in any way. The target is $\mu=\scoE Y_1$. Let $f_{-i}$ be a prediction rule that is trained without $x_i$ and without the $U_j$. Starting from the estimate
\begin{equation}\label{sco:est}
\hat\mu=\frac1n\sum_{i=1}^n\bigl(Y_i-f_{-i}(Z_i)\bigr)+\frac1M\sum_{j=1}^M\frac1n\sum_{i=1}^nf_{-i}(U_j),
\end{equation}
\emph{is there a computable interval that contains $\mu$ with probability at least $1-\alpha$ for every law $P$ and at every sample size, and whose expected length is smaller than that of honest splitting, with the same numbers of observations, on explicitly described panels with many identical or nearly identical judges?}

\subsection{The answer}
Yes, on panels that are built for this purpose. This answers the existence question, not the whole program. Our interval uses the changes of the fitted rule, through the stability of the picked rule when one observation is left out. It does not use the covariance of the judges' scores. We compare it with splits whose interval is valid for every fixed rule, also when the judges' scores follow different laws in the two samples. We call these splits honest. After42 gives no formal definition of the word, but the baseline that it describes has this property.

Proposition~\ref{sco:cov} gives an interval that uses every trusted score twice and is valid for every law $P$ and all $n,M\ge1$. The rule is picked from a finite list that is fixed in advance, by a deterministic learner that does not see the order of the observations. The length of the list does not enter. After42 reserves a part of the cheap sample for the design of the learning rule. A list that is fixed in advance does not need this, so reserved observations may be left unused. Theorem~\ref{sco:main} is about the gain. On explicit panels of nearly identical judges, where the trusted score is a noiseless function of the judges' scores and this function is in the list, let the learner pick a rule with the least total error. Then for all large $n$ our interval has expected length at most $C/n$ if $M\ge n^2$. Every honest split has expected length at least $b/\sqrt n$, on average over the hidden functions, for every size of the training part, every learner, every number of cheap observations and every method for the interval. The constants $C,b>0$ depend only on $\alpha$. So the gain has no upper limit as $n$ grows.

The estimate~\eqref{sco:est} is the cross-prediction estimate of Zrnic and Cand\`es~\cite{scoZC24} with $n$ folds. They showed that it is unbiased. They also proved that it gives asymptotically valid intervals if the predictions are stable in their sense, the ratio of the two sample sizes has a limit, two variances have nonzero limits, and these variances are estimated consistently. They note that this stability may fail if the number of folds grows with the sample, as with $n$ folds. In their experiments the method is more powerful than splitting. Intervals that are valid at finite sample size and also learn from the scores they use are known in sequential form, where each prediction uses only earlier scores~\cite{scoCSG25,scoGHLZ26}. Proposition~\ref{sco:cov} follows in a few lines from known ideas. We say more about earlier work at the end of this section.

\subsection{The interval}
Fix measurable functions $g_1,\dots,g_N\colon[0,1]^K\to[0,1]$, the \emph{list of rules}. A \emph{learner} $A$ assigns to every finite multiset $D$ of observations an index $A(D)\in\{1,\dots,N\}$. So it is deterministic and does not see the order of the observations. We assume that $A(\{x_1,\dots,x_n\})$ is a measurable function of $(x_1,\dots,x_n)$ for every $n$. Let $D=\{x_1,\dots,x_n\}$, as a multiset. We call $D$ \emph{stable} if leaving out any single observation does not change the index $A(D)$. If two entries of the list are the same function, then switching between them counts as a change.

If $D$ is stable, let $f=g_{A(D)}$ be the picked rule, $a=\sum_{i=1}^n|Y_i-f(Z_i)|$ its total error and
\begin{equation}\label{sco:int}
I=[c-R,c+R]\cap[0,1],\qquad c=\frac1M\sum_{j=1}^Mf(U_j),\qquad R=\frac{2(a+1)}{\alpha(n+1)}+\sqrt{\frac{\log(8/\alpha)}{2M}} .
\end{equation}
If $D$ is not stable, we use the trusted scores alone: with $\bar Y=\frac1n\sum_iY_i$,
\begin{equation}\label{sco:fallback}
I=[\bar Y-R',\bar Y+R']\cap[0,1],\qquad R'=\sqrt{\frac{\log(8/\alpha)}{2n}} .
\end{equation}

We also consider cheap observations with an arbitrary law $H$ on $[0,1]^K$. For a rule $f$ let
\begin{equation}\label{sco:tau}
\tau_f(P,H)=\scoE_P\bigl[Y-f(Z)\bigr]+\scoE_H\bigl[f(U)\bigr],
\end{equation}
where $(Z,Y)$ has the law $P$ and $U$ has the law $H$. If $H$ is the law of $Z$, then $\tau_f(P,H)=\mu$.

\begin{scoproposition}\label{sco:cov}
Let $n,M\ge1$ and $0<\alpha<1$. For every law $P$ on $[0,1]^K\times[0,1]$, every finite list of rules and every learner the following hold.
\begin{enumerate}
\item[(a)] If the cheap observations have the law of $Z_1$, then $\scoP(\mu\in I)\ge1-\alpha$.
\item[(b)] If the cheap observations have an arbitrary law $H$ on $[0,1]^K$, then the probability that $D$ is stable, $\tau_f(P,H)\in[0,1]$ for the picked rule $f$, and $\tau_f(P,H)\notin I$ is at most $\alpha$.
\item[(c)] If $D$ is stable, then the estimate~\eqref{sco:est} with $f_{-i}=g_{A(D\setminus\{x_i\})}$ lies in $[c-R,c+R]$.
\end{enumerate}
\end{scoproposition}

\subsection{The gain over splitting}\label{sco:gain}
\emph{The panels.} Let $n$ be so large that $k=n-4\lceil\log_2n\rceil\ge1$, and let $q\ge1$ and $0<\scoeps\le\frac12$. Let $W_0,\dots,W_k\in\{0,1\}$ and $B\in\{\frac14,\frac12\}$ be independent fair coin flips. One plain judge gives the score $B$. For each $i=0,\dots,k$ there are $q$ identical judges that give the score $B+\scoeps W_i$. So $K=1+(k+1)q$, and the scores of two judges never differ by more than $\scoeps$. Let $H$ be the law of the vector $Z$ of these scores. For $s\subseteq\{1,\dots,k\}$ let $g_s(z)=1$ if the number of $i\in\{0\}\cup s$ for which the first judge of group $i$ has a higher score than the plain judge is odd, and $g_s(z)=0$ otherwise. Let $P_s$ be the law of $(Z,g_s(Z))$. So under $P_s$ the trusted score is the parity of $W_0+\sum_{i\in s}W_i$, without noise. The law $H$ of the judges' scores is the same for all $s$. The list of rules consists of the $2^k$ functions $g_s$. A \emph{least-error learner} is a learner for this list such that $A(D)$ always minimizes the total error $\sum_{(z,y)\in D}|y-g_t(z)|$ over $t\subseteq\{1,\dots,k\}$. Such learners exist, for this and for every finite nonempty list: take the first minimizer in a fixed order. It depends measurably on the observations, because it is determined by finitely many inequalities between measurable functions.

\emph{Honest splits.} Let $0\le m\le n$ and $M'\ge0$. A split trains a rule $f\colon[0,1]^K\to[0,1]$ on $x_1,\dots,x_m$, by any method whose results are measurable functions. Then it computes an interval $J=J_f$ from $f$, the other $r=n-m$ observations and $M'$ cheap observations, by any method. We call it \emph{honest} at level $1-\alpha$ if for every fixed measurable $f\colon[0,1]^K\to[0,1]$ and all laws $P$ and $H$ with $\tau_f(P,H)\in[0,1]$,
\begin{equation}\label{sco:honest}
\scoP\bigl(\tau_f(P,H)\in J_f\bigr)\ge1-\alpha,
\end{equation}
where the $r$ observations have the law $P$ and the cheap ones the law $H$. This definition is ours. An example is the usual method, which is also After42's baseline: add the endpoints of an interval for $\scoE_P[Y-f(Z)]$ and one for $\scoE_H[f(U)]$ whose error probabilities sum to $\alpha$. We write $\scolen J$ for the length of $J$.

\begin{scotheorem}\label{sco:main}
Let $0<\alpha<1$. There are constants $C,b>0$ and $n_0$ that depend only on $\alpha$ such that the following hold for all $n\ge n_0$, all $q\ge1$ and all $0<\scoeps\le\frac12$. We write $\scoE_s$ for the expectation when the observations have the law $P_s$ and the cheap observations have the law $H$.
\begin{enumerate}
\item[(a)] If $M\ge n^2$, then for every least-error learner and every $s\subseteq\{1,\dots,k\}$ the interval $I$ in~\eqref{sco:int} and~\eqref{sco:fallback} satisfies $\scoE_s\scolen I\le C/n$.
\item[(b)] For all $0\le m\le n$ and $M'\ge0$, every honest split at level $1-\alpha$ satisfies
\[
\frac1{2^k}\sum_{s\subseteq\{1,\dots,k\}}\scoE_s\scolen J\ge\frac b{\sqrt n} .
\]
\end{enumerate}
Consequently, for every $G>0$ there is a number $n_1$ that depends only on $\alpha$ and $G$ such that for all $n\ge n_1$, $M\ge n^2$, $q$ and $\scoeps$ as above, the average in {\rm(b)} is, for every honest split, at least $G$ times the expected length in {\rm(a)}, for every least-error learner and every $s$.
\end{scotheorem}

The reason is simple. There are $2^k$ possible rules, and a noiseless trusted score gives at most one bit. So the rule can be learned only from almost all $n$ scores. A split with $m\le k-2$ has not learned it. A split with $m\ge k-1$ has only $O(\log n)$ scores left for the correction.

\emph{What the two intervals promise.} Proposition~\ref{sco:cov}(b) is about the same target $\tau_f(P,H)$ as~\eqref{sco:honest}, for the same laws, but it is weaker in form. It bounds the probability that $D$ is stable and the target is missed. It is not a statement given that $D$ is stable or given the picked rule, and it promises nothing if $D$ is not stable. An honest split has to cover the target for every fixed rule. If both samples have the same law of judges' scores, then our interval covers $\mu$ without any such exception, by Proposition~\ref{sco:cov}(a).

\subsection{Proof of Proposition~\ref{sco:cov}}
The main step holds for all bounded losses. In the next proposition, $x_1,\dots,x_n$ are independent observations in any measurable space with the same law $P$, a learner is defined as above, and so is a stable multiset.

\begin{scoproposition}\label{sco:del}
Let $n\ge0$ and $\delta>0$, let $\ell_1,\dots,\ell_N$ be measurable functions with values in $[0,1]$, and let $L_j=\int\ell_j\,dP$. Let $D=\{x_1,\dots,x_n\}$ and $a=\sum_{i=1}^n\ell_{A(D)}(x_i)$. Then
\[
\scoP\Bigl(D\text{ is stable and }L_{A(D)}>\frac{a+1}{\delta(n+1)}\Bigr)\le\delta .
\]
\end{scoproposition}

\begin{proof}
Let $x_0$ be one more independent observation with the law $P$. For $0\le l\le n$ let $T_l$ be the multiset of $x_0,\dots,x_n$ without $x_l$, so that $T_0=D$. Call $l$ good if $T_l$ is stable. If $l\ne l'$ are both good, then leaving out $x_{l'}$ from $T_l$ and leaving out $x_l$ from $T_{l'}$ gives the same multiset, so $A(T_l)=A(T_{l'})$. Hence there is one index $j$ with $A(T_l)=j$ for all good $l$. Let $\lambda_l=\ell_j(x_l)$ and $\Lambda=\sum_{l=0}^n\lambda_l$. For good $l$, the total loss $a_l$ of the picked rule on $T_l$ is $\Lambda-\lambda_l\ge\Lambda-1$. Therefore
\begin{equation}\label{sco:evalue}
\sum_{l\text{ good}}\frac{\ell_{A(T_l)}(x_l)}{a_l+1}\le\sum_{l=0}^n\frac{\lambda_l}{\Lambda}=1
\end{equation}
if $\Lambda>0$, and the left side is $0$ if $\Lambda=0$ or if no $l$ is good. The left side is a sum over $l=0,\dots,n$ of terms that we set to $0$ if $l$ is not good. These terms have the same expectation, because $x_0,\dots,x_n$ are exchangeable and $A$ does not see the order. So the term with $l=0$ has expectation at most $1/(n+1)$. Given $x_1,\dots,x_n$, the observation $x_0$ has the law $P$. Hence
\[
\scoE\Bigl[\scoind{D\text{ is stable}}\,\frac{L_{A(D)}}{a+1}\Bigr]\le\frac1{n+1},
\]
and Markov's inequality gives the claim.
\end{proof}

In the language of e-values, \eqref{sco:evalue} says that $n+1$ times the term with $l=0$ is an e-value for exchangeability~\cite[Theorem~1]{scoKon26}. The index $j$ is common to all good $l$, but it can depend on $x_0,\dots,x_n$. There is an analogy to selective inference~\cite{scoZF24}, where a target that is selected with the data is replaced by a set of targets that is fixed by the law of the data.

\begin{proof}[Proof of Proposition~\ref{sco:cov}]
(b) We apply Proposition~\ref{sco:del} with the losses $|y-g_i(z)|$ and $\delta=\alpha/2$. Except on an event of probability at most $\alpha/2$, if $D$ is stable then
\begin{equation}\label{sco:first}
\bigl|\scoE_P[Y-f(Z)]\bigr|\le\scoE_P|Y-f(Z)|\le\frac{2(a+1)}{\alpha(n+1)},
\end{equation}
where $f$ is the picked rule and $(Z,Y)$ is a new observation. Given $D$, the numbers $f(U_j)\in[0,1]$ are independent with mean $\scoE_H[f(U)]$. By Hoeffding's inequality~\cite{scoHoe63}, the probability that $c$ differs from this mean by more than $\sqrt{\log(8/\alpha)/(2M)}$ is at most $2e^{-\log(8/\alpha)}=\alpha/4$. If $D$ is stable and neither exception occurs, then $|\tau_f(P,H)-c|\le R$, and $\tau_f(P,H)\in I$ if it is in $[0,1]$. So the probability in~(b) is at most $\frac34\alpha$.

(a) If $H$ is the law of $Z_1$, then $\tau_f(P,H)=\mu\in[0,1]$. So the probability that $D$ is stable and $\mu\notin I$ is at most $\frac34\alpha$. If $D$ is not stable and $\mu\notin I$, then $|\bar Y-\mu|>R'$, and this has probability at most $\alpha/4$ by Hoeffding's inequality.

(c) If $D$ is stable, then all $f_{-i}$ are equal to $f$, so $\hat\mu-c=\frac1n\sum_i(Y_i-f(Z_i))$. Since $2n\ge n+1$ and $\alpha<1$, we get $|\hat\mu-c|\le\frac an\le\frac{2a}{n+1}\le R$.
\end{proof}

\subsection{Proof of Theorem~\ref{sco:main}}
Let $Z$ have the law $H$, and let $\chi_s=2g_s(Z)-1\in\{-1,1\}$ for $s\subseteq\{1,\dots,k\}$.

\begin{scolemma}\label{sco:char}
We have $\scoE\chi_s=0$ for all $s$ and $\scoE\chi_s\chi_t=0$ for $s\ne t$. So $\scoE g_s(Z)=\frac12$, and $g_s(Z)\ne g_t(Z)$ with probability $\frac12$ if $s\ne t$.
\end{scolemma}

\begin{proof}
Since $\scoeps>0$, a judge of group $i$ has a higher score than the plain judge if and only if $W_i=1$. So $\chi_s=-\prod_{i\in\{0\}\cup s}(-1)^{W_i}$, and for $s\ne t$ the product $\chi_s\chi_t$ is the product of the $(-1)^{W_i}$ over the indices $i$ that lie in exactly one of $s$ and $t$. A product of these independent signs over a nonempty set of indices has mean $0$. The other claims follow, since $\chi_s\chi_t=-1$ if and only if $g_s(Z)\ne g_t(Z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sco:main}{\rm(a)}]
Let the observations have the law $P_s$, and let $n\ge2$. The rule $g_s$ has total error $0$. For $t\ne s$ the total error of $g_t$ is the number of $i$ with $g_t(Z_i)\ne g_s(Z_i)$. By Lemma~\ref{sco:char} this is a sum of $n$ independent fair coin flips, so it is at most $1$ with probability $(n+1)2^{-n}$. Hence, except on an event of probability at most
\[
2^k(n+1)2^{-n}=(n+1)2^{-4\lceil\log_2n\rceil}\le\frac{n+1}{n^4}\le\frac1n,
\]
all rules $g_t$ with $t\ne s$ have total error at least $2$. Then they still have total error at least $1$ if one observation is left out, while $g_s$ has total error $0$. So the learner picks $s$ from $D$ and from every multiset that arises from $D$ by leaving out one observation. Hence $D$ is stable, $a=0$, and by~\eqref{sco:int} and $M\ge n^2$
\[
\scolen I\le2R\le\frac4{\alpha n}+\frac{\sqrt{2\log(8/\alpha)}}n .
\]
On the exceptional event $\scolen I\le1$. So (a) holds with $C=4/\alpha+\sqrt{2\log(8/\alpha)}+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sco:main}{\rm(b)}]
We use that an interval $J$ satisfies $\scolen J\ge\int_\Theta\scoind{\theta\in J}\,d\theta$ for every interval $\Theta$, so that
\begin{equation}\label{sco:pratt}
\scoE\scolen J\ge\int_\Theta\scoP(\theta\in J)\,d\theta .
\end{equation}
This is one half of Pratt's identity for the expected length~\cite{scoPra61}. All laws that we use have finite support, so there are no questions of measurability. We fix $s$ and the training observations, and hence the trained rule $f$. In Cases~1 and~2(ii), $\scoP$ and $\scoE$ refer to the $r=n-m$ other observations, with the law $P_s$, and to the $M'$ cheap observations, with the law $H$.

\emph{Case 1: $m\ge k-1$.} Then $r\le n-k+1=4\lceil\log_2n\rceil+1$. For $0\le v<1$ let $P_{s,v}$ be the law that arises from $P_s$ if the trusted score is replaced by $1$ with probability $v$, independently of everything else. The judges' scores still have the law $H$, so $\tau_f(P_{s,v},H)=\scoE_{P_{s,v}}Y=\frac{1+v}2\in[0,1]$. With probability $(1-v)^r$ none of the $r$ trusted scores is replaced. So the probability under $P_{s,v}$ of any event is at least $(1-v)^r$ times its probability under $P_s$. By~\eqref{sco:honest},
\[
\scoP\Bigl(\frac{1+v}2\notin J\Bigr)\le\frac\alpha{(1-v)^r} .
\]
Let $v_0=\frac{1-\alpha}{2(r+1)}$. For $0\le v\le v_0$ we have $(1-v)^r\ge1-rv\ge\frac{1+\alpha}2$, and so $\frac{1+v}2\in J$ with probability at least $1-\frac{2\alpha}{1+\alpha}=\frac{1-\alpha}{1+\alpha}$. By~\eqref{sco:pratt} with $\theta=\frac{1+v}2$,
\begin{equation}\label{sco:late}
\scoE\scolen J\ge\frac{v_0}2\cdot\frac{1-\alpha}{1+\alpha}=\frac{(1-\alpha)^2}{4(1+\alpha)(r+1)}\ge\frac{(1-\alpha)^2}{8(1+\alpha)(2\lceil\log_2n\rceil+1)} .
\end{equation}

\emph{Case 2: $m\le k-2$.}

(i) \emph{The rule has not been learned.} We fix only the judges' scores $z_1,\dots,z_m$ in the training observations. Their law does not depend on $s$. The trained rule depends on $s$ only through the vector $y=(g_s(z_1),\dots,g_s(z_m))\in\{0,1\}^m$ of trusted scores. Let $f_y$ be the rule that belongs to $y$, and let $\Sigma_y$ be the set of all $s$ that give the vector $y$. Since $|2f_y-1|\le1$, the Cauchy--Schwarz inequality and Lemma~\ref{sco:char} give
\[
\sum_{s\in\Sigma_y}\scoE\bigl[(2f_y(Z)-1)\chi_s\bigr]\le\Bigl(\scoE\Bigl(\sum_{s\in\Sigma_y}\chi_s\Bigr)^2\Bigr)^{1/2}=|\Sigma_y|^{1/2} .
\]
The sets $\Sigma_y$ form a partition of the $2^k$ sets $s$, and there are at most $2^m$ of them. By the Cauchy--Schwarz inequality, the sum of the numbers $|\Sigma_y|^{1/2}$ is at most $(2^m2^k)^{1/2}$. Let $f_s$ be the trained rule if the truth is $s$. We have shown that the average of $\scoE[(2f_s(Z)-1)\chi_s]$ over all $s$ is at most $2^{(m-k)/2}\le\frac12$. Let $d_s=\scoE|g_s(Z)-f_s(Z)|$. Since $g_s(Z)\in\{0,1\}$ and $0\le f_s(Z)\le1$, we have $|g_s(Z)-f_s(Z)|=\frac12\bigl(1-(2f_s(Z)-1)\chi_s\bigr)$. So
\begin{equation}\label{sco:avg}
\frac1{2^k}\sum_sd_s\ge\frac14 .
\end{equation}

(ii) \emph{A rule that has not been learned gives long intervals.} Now fix $s$ and all training observations, and write $f=f_s$ and $d=d_s$. For $|\lambda|\le\frac12$ let $P_s^\lambda$ be the law with density $1+\lambda\chi_s$ with respect to $P_s$, where $\chi_s=2g_s(z)-1$ is regarded as a function of the judges' scores $z$. This is a probability law by Lemma~\ref{sco:char}. It changes the law of the judges' scores, but we keep the law $H$ for the cheap observations. Since $(g_s-f)\chi_s=|g_s-f|$,
\[
\tau_f(P_s^\lambda,H)=\scoE\bigl[(g_s(Z)-f(Z))(1+\lambda\chi_s)\bigr]+\scoE f(Z)=\tfrac12+\lambda d\in[0,1] .
\]
Let $F$ be the event that $\frac12+\lambda d\notin J$. By~\eqref{sco:honest} it has probability at most $\alpha$ if the $r$ observations have the law $P_s^\lambda$. We write $\scoE^\lambda$ for the expectation in this case. Let $L$ be the product of the $r$ densities. By the Cauchy--Schwarz inequality,
\[
\scoP(F)=\scoE^\lambda\bigl[\mathbf 1_FL^{-1}\bigr]\le\sqrt\alpha\,\bigl(\scoE^\lambda[L^{-2}]\bigr)^{1/2}=\sqrt\alpha\,\bigl(\scoE[L^{-1}]\bigr)^{1/2}=\sqrt\alpha\,(1-\lambda^2)^{-r/2},
\]
because $\scoE[1/(1+\lambda\chi_s)]=\frac12\bigl(\frac1{1+\lambda}+\frac1{1-\lambda}\bigr)=1/(1-\lambda^2)$. For $0\le u\le\frac12$ we have $1/(1-u)\le e^{2u}$. So $\scoP(F)\le\sqrt\alpha\,e^{r\lambda^2}\le\sqrt\alpha\,e^{n\lambda^2}$. Let
\[
\kappa=\min\Bigl(\frac14,\ \log\frac{1+\sqrt\alpha}{2\sqrt\alpha}\Bigr)>0 .
\]
If $\lambda^2\le\kappa/n$, then $|\lambda|\le\frac12$ and $\scoP(F)\le\frac{1+\sqrt\alpha}2$, so $\frac12+\lambda d\in J$ with probability at least $\frac{1-\sqrt\alpha}2$. By~\eqref{sco:pratt} with $\theta=\frac12+\lambda d$,
\[
\scoE\scolen J\ge2d\sqrt{\frac\kappa n}\cdot\frac{1-\sqrt\alpha}2=(1-\sqrt\alpha)\sqrt{\frac\kappa n}\;d_s .
\]
We average over $s$, for fixed $z_1,\dots,z_m$, and use~\eqref{sco:avg}. Then we average over $z_1,\dots,z_m$. The result is the inequality in~(b) with $b=\frac14(1-\sqrt\alpha)\sqrt\kappa$.

In Case~1 the right side of~\eqref{sco:late} is at least $b/\sqrt n$ if $n$ is large enough, depending on $\alpha$. This holds for every $s$ and all training observations, and so also on average.
\end{proof}

The last claim of Theorem~\ref{sco:main} follows from (a) and (b), since $GC/n\le b/\sqrt n$ if $\sqrt n\ge GC/b$.\qed

\subsection{Limits}
The panels are built for the purpose, with a trusted score that has no noise and a list that contains the true rule. We make no statement about real judges. Our interval can be shorter than one from the trusted scores alone only if leaving out one observation never changes the picked rule and if this rule has a small total error, since $R\ge2(a+1)/(\alpha(n+1))$. The learner has to be deterministic, may not see the order of the observations, and picks from a finite list. The question suggests a correction that uses the covariance of the judges' scores, and our interval does not use it. The bound for splits is an average over $s$. It cannot hold for each $s$, because a split that always takes the rule $g_s$ can be short if $s$ is the truth. It also does not cover splits that are valid only if the judges' scores have the same law in both samples. The constants are not optimized: for $\alpha=0.05$ our bound $C/n$ is smaller than $b/\sqrt n$ only for $n$ above about $750{,}000$.

\subsection{Earlier work}
Prediction-powered inference~\cite{scoABF23} combines a small labeled sample with predictions on a large unlabeled one. Cross-prediction~\cite{scoZC24} and the sequential methods~\cite{scoCSG25,scoGHLZ26} are described above. The nearest relatives of Proposition~\ref{sco:del} that we know are error bounds for stable compression schemes~\cite{scoBHMZ20}. There the learner keeps a small part of the sample, and leaving out other observations does not change what it keeps. Wu~\cite{scoWu26} also uses overlapping samples and stability to force one common predictor, for lower bounds on the size of such schemes. That reuse can beat a split is known in other forms. Blum, Kalai and Langford~\cite{scoBKL99} compare a cross-validation estimate of the error of a learner that ignores the order with the estimate from a single held-out fold. They compare the first with the average true error of the rules trained without one fold each, and the second with the true error of its own rule. If the set of possible examples is finite, the held-out estimate is not always perfect, and there are more than two and fewer than $n$ folds, then the first difference has strictly smaller absolute moments of every order $\ge2$ (their Theorem~2). They also point out that a hidden exact predictor among many features leads to a threshold in the number of training examples, which is the mechanism behind our panels. Steinberger and Leeb~\cite[Section~3.4]{scoSL23} give an asymptotic example with least squares in which a leave-one-out prediction interval has length about $4.7$ and a split one about $9$. We know~\cite{scoPra61} only from later accounts.
\section{Queues behind a slow station that keeps moving}\label{que:sec:joint}

\subsection{The question}
Fix $0<r<1$ and $\rho>r/(1-r)$. For $n\ge2$ put $M=\lfloor\rho n\rfloor$ particles on $n$ vertices, and let $\eta_i$ be the number of particles at vertex $i$. One vertex $B$ is the \emph{bottleneck}. Every vertex $i$ with $\eta_i>0$ sends out particles, one at a time, at rate $1$ if $i\ne B$ and at rate $r$ if $i=B$. Each particle goes to one of the other $n-1$ vertices, chosen uniformly. Independently, at rate $\mu_n>0$, the bottleneck is replaced by a vertex chosen uniformly from all $n$ vertices. This is a Markov chain with states $(\eta,B)$. A particle can move from any occupied vertex to any other vertex, and every vertex can become the bottleneck. So the chain is irreducible on a finite set and has exactly one stationary law $\pi_n$. (This holds for every $\rho\ge0$.) Let $\eta_{(1)}\ge\dots\ge\eta_{(n)}$ be the ranked occupancies under $\pi_n$, and put $\eta_{(j)}=0$ for $j>n$.

Question \href{https://after42.org/questions.html\#q=math-26}{math-26} of After42~\cite{a42:Nie}, ``A condensate chasing a moving bottleneck'', is the following. Suppose that $n\mu_n\to\lambda\in(0,\infty)$. What is the weak limit of $(\eta_{(j)}/n)_{j\ge1}$ in the coordinatewise topology? Does it give positive probability to two or more positive coordinates?

If the bottleneck never moves, it collects the excess mass $\rho-r/(1-r)$, in units of $n$ particles. This is computed in \cite[Section~5.2]{que:EH05} for a one-dimensional lattice, and the stationary weights are the same here. A queue of order $n$ needs a time of order $n$ to drain, and this is also the time between two moves of the bottleneck here. So the old queues may still be there when new ones grow.

\subsection{The answer}
We answer both parts. The limit exists and is the same for all sequences $\mu_n$ with $n\mu_n\to\lambda$. We describe it as the only law that is invariant under an explicit random map, and we have no closed formula for it. The second answer is yes: for every $k\ge1$ the limit has exactly $k$ positive coordinates with positive probability.

The reason is as follows. Measure time in units of $n$ and queues in units of $n$ particles. Let $m$ be the mass that is not in large queues. It turns out that, averaged over time, a fraction $m/(1+m)$ of the servers is busy, so every vertex receives particles at the rate $m/(1+m)$. Hence the queue at the bottleneck grows at speed $m/(1+m)-r$ if this is positive, and a large queue at any other vertex shrinks at speed $1/(1+m)$ until it is empty. At rate $\lambda$ the bottleneck moves. Its queue is then abandoned, and a new queue starts from $0$, because most vertices have small queues. An abandoned queue of mass $x$ lives at least for the time $x$, and in this time the bottleneck can move again, any number of times.

To solve these equations, let $u$ be the mass that a surviving abandoned queue has lost since the last move, so that $du=dt/(1+m)$. Let $F$ be the total mass of the abandoned queues, $a$ the mass at the bottleneck, and
\[
b=1-r,\qquad q=\rho-\frac r{1-r}>0 .
\]
Then $m=\rho-F-a$ and $da/du=m-r(1+m)=b(q-F-a)$. A new queue stays at $0$ while $F>q$, and then it solves this linear equation. This leads to the following definitions.

Let $\queS$ be the set of all $z=(a;y_1,y_2,\dots)$ with $a\ge0$, $y_1\ge y_2\ge\dots\ge0$ and $a+\sum_ky_k\le\rho$, with the coordinatewise topology. Here $a$ is the mass at the bottleneck and the $y_k$ are the other masses. Since $y_k\le\rho/k$, this is the topology of the metric $|z-z'|=\max(|a-a'|,\sup_k|y_k-y_k'|)$. The set $\queS$ is a closed subset of a product of compact intervals, so it is compact. Let $\queR(z)=(x_1,x_2,\dots)$ be the list of the numbers $a,y_1,y_2,\dots$ in decreasing order, that is, $x_1=\max(a,y_1)$ and $x_{k+1}=\max(y_{k+1},\min(a,y_k))$. The map $\queR$ is continuous. For $z\in\queS$ with $\queR(z)=(x_1,x_2,\dots)$ and $u\ge0$ let $v_+=\max(v,0)$ and
\begin{align*}
F_z(u)&=\sum_{k\ge1}(x_k-u)_+,\qquad
A_z(u)=b\int_0^ue^{-b(u-v)}\bigl(q-F_z(v)\bigr)_+\,dv,\\
\tau_z(u)&=\int_0^u\bigl(1+\rho-F_z(v)-A_z(v)\bigr)\,dv .
\end{align*}
Suppose that the bottleneck leaves its place in the state $z$. Then $F_z(u)$ is the mass of the abandoned queues when each of them has lost $u$ or is empty, $A_z(u)$ is the mass of the new queue at that moment, and $\tau_z(u)$ is the time that this takes.

\begin{proposition}\label{que:prop:flow}
Let $0<r<1$ and $\rho>r/(1-r)$. For all $z\in\queS$ and $t\ge0$ there is exactly one $u\ge0$ with $\tau_z(u)=t$. Call it $d_z(t)$ and put
\[
\Phi_t(z)=\Bigl(A_z(d_z(t));\,(x_1-d_z(t))_+,\,(x_2-d_z(t))_+,\dots\Bigr),\qquad (x_1,x_2,\dots)=\queR(z).
\]
Then $\Phi_t(z)\in\queS$, and $(z,t)\mapsto\Phi_t(z)$ is continuous on $\queS\times[0,\infty)$.
\end{proposition}

So $\Phi_t(z)$ is the state at time $t$ if the bottleneck leaves at time $0$ in the state $z$ and does not move again.

\begin{theorem}\label{que:thm:law}
Let $0<r<1$, $\rho>r/(1-r)$ and $\lambda>0$. There is exactly one probability law $\nu$ on $\queS$ with the following property. If $Z$ has the law $\nu$ and $T$ is independent of $Z$ and exponentially distributed with rate $\lambda$, then $\Phi_T(Z)$ has the law $\nu$.
\end{theorem}

So $\nu$ is the law of the limiting system just before a move of the bottleneck. Since the moves come at a constant rate, one can also think of it as the stationary law at a fixed time. The proofs do not use this.

\begin{theorem}\label{que:thm:limit}
Let $0<r<1$, $\rho>r/(1-r)$ and $\lambda>0$, and let $\mu_n>0$ $(n\ge2)$ satisfy $n\mu_n\to\lambda$. Let $(\eta,B)$ have the stationary law $\pi_n$, and let $\omega_n\in\queS$ consist of $\eta_B/n$ and of the numbers $\eta_i/n$ $(i\ne B)$ in decreasing order, followed by zeros. Then, as $n\to\infty$, $\omega_n$ converges in law to $\nu$, and $(\eta_{(j)}/n)_{j\ge1}$ converges in law to $\queR(Z)$, where $Z$ has the law $\nu$ of Theorem~\ref{que:thm:law}. Both statements refer to the coordinatewise topology.
\end{theorem}

\begin{theorem}\label{que:thm:count}
Let $0<r<1$, $\rho>r/(1-r)$ and $\lambda>0$, and let $Z$ have the law $\nu$ of Theorem~\ref{que:thm:law}. Almost surely, the bottleneck mass of $Z$ is positive and $\queR(Z)$ has only finitely many positive entries. For every $k\ge1$ the probability that $\queR(Z)$ has exactly $k$ positive entries is positive. In particular, the probability of at least two positive entries is strictly between $0$ and $1$.
\end{theorem}

By Theorems~\ref{que:thm:limit} and~\ref{que:thm:count}, $\liminf_n\queP(\eta_{(2)}>\queeps n)>0$ for all small $\queeps>0$, because the set of lists with $x_2>\queeps$ is open.

\subsection{Proof of Proposition~\ref{que:prop:flow}}
Fix $z$ and omit it from the notation. The sum $F$ is dominated by $\sum x_k\le\rho$, so $F$ is continuous. It is nonincreasing with values in $[0,\rho]$, and $F(u)=0$ for $u\ge\rho$. Since $(q-F)_+$ is nondecreasing, the definition of $A$ gives
\begin{equation}\label{que:eq:A}
0\le A\le(q-F)_+,\qquad A+F\le\max(q,F)\le\rho,\qquad A'=b\bigl((q-F)_+-A\bigr).
\end{equation}
So the integrand of $\tau$ lies between $1$ and $1+\rho$, and
\begin{equation}\label{que:eq:tau}
u-v\le\tau(u)-\tau(v)\le(1+\rho)(u-v)\qquad(0\le v\le u).
\end{equation}
Hence $\tau$ is a bijection of $[0,\infty)$, and $t/(1+\rho)\le d(t)\le t$. By~\eqref{que:eq:A}, $\Phi_t(z)\in\queS$.

Now let $z_j\to z$ in $\queS$ and $t_j\to t$. We write $F_j$ for $F_{z_j}$, and so on. The entries of $\queR(z_j)$ converge to those of $\queR(z)$. For $u>0$ only entries with index $k<\rho/u$ contribute to $F_j(u)$, since $kx_k\le\rho$. So $F_j(u)\to F(u)$ for every $u>0$. By dominated convergence $\int_0^U|F_j-F|\,du\to0$ for every $U$, and hence $A_j\to A$ and $\tau_j\to\tau$ uniformly on $[0,U]$. By~\eqref{que:eq:tau},
\[
|d_j(t_j)-d(t)|\le|t_j-\tau_j(d(t))|\longrightarrow|t-\tau(d(t))|=0 .
\]
So all coordinates of $\Phi_{t_j}(z_j)$ converge to those of $\Phi_t(z)$.\qed

\subsection{Proof of Theorem~\ref{que:thm:law}}
Let $C(\queS)$ be the space of continuous real functions on $\queS$, and for $f\in C(\queS)$ let
\[
Kf(z)=\queE f(\Phi_T(z))=\int_0^\infty\lambda e^{-\lambda t}f(\Phi_t(z))\,dt .
\]
By Proposition~\ref{que:prop:flow} and dominated convergence, $Kf\in C(\queS)$. A law $\nu$ has the property in the theorem if and only if $\nu(Kf)=\nu(f)$ for all $f\in C(\queS)$. We compare every $z$ with the state $o=(0;0,0,\dots)$, for which $F_o=0$ and $A_o(u)=q(1-e^{-bu})$.

For $u\ge\rho$ we have $F_z(u)=0$, so $A_z'=b(q-A_z)$ on $[\rho,\infty)$. Let $a_*=A_o(\rho)=q(1-e^{-b\rho})$. The definition of $A_z$ gives $A_z(\rho)\le a_*$, and
\[
A_z(2\rho)=q-(q-A_z(\rho))e^{-b\rho}\ge a_* .
\]
So there is $u_z\in[\rho,2\rho]$ with $A_z(u_z)=a_*$. From then on both states have no abandoned queues and the same equation for the new queue. Hence $A_z(u_z+v)=A_o(\rho+v)$ for $v\ge0$. With $s_z=\tau_z(u_z)$ and $s_o=\tau_o(\rho)$ it follows that $\tau_z(u_z+v)-s_z=\tau_o(\rho+v)-s_o$, and therefore
\[
\Phi_{s_z+t}(z)=\Phi_{s_o+t}(o)\qquad(t\ge0).
\]
By~\eqref{que:eq:tau}, $s_z\le2\rho(1+\rho)$. For $f\ge0$ we get
\[
Kf(z)\ge\int_0^\infty\lambda e^{-\lambda(s_z+t)}f(\Phi_{s_z+t}(z))\,dt\ge\beta\kappa(f),
\]
where
\[
\beta=e^{-2\lambda\rho(1+\rho)}\in(0,1),\qquad \kappa(f)=\int_0^\infty\lambda e^{-\lambda t}f(\Phi_{s_o+t}(o))\,dt .
\]
So $K=\beta\kappa+(1-\beta)K'$, where $K'$ is linear and positive and $K'1=1$. Let $\queosc(f)=\max f-\min f$. Since $K'f$ takes values between $\min f$ and $\max f$, we have
\begin{equation}\label{que:eq:osc}
\queosc(Kf)\le(1-\beta)\queosc(f)\qquad(f\in C(\queS)).
\end{equation}
Also $\min f\le\min Kf$ and $\max Kf\le\max f$. So $K^jf$ converges uniformly to a constant $\ell(f)$ as $j\to\infty$. The functional $\ell$ is linear and positive, $\ell(1)=1$ and $\ell(Kf)=\ell(f)$. By Riesz's theorem it is the integral with respect to a probability law $\nu$, which has the required property. If $\nu'$ is another such law, then $\nu'(f)=\nu'(K^jf)\to\ell(f)$, so $\nu'=\nu$.\qed

\subsection{Proof of Theorem~\ref{que:thm:count}}
Let $Z$ and $T$ be as in Theorem~\ref{que:thm:law}, so that $\Phi_T(Z)$ has the law $\nu$. Let $\queC$ be the closed set of all $z\in\queS$ with $a+\sum_ky_k\le q$, and let $t_*=\rho(1+\rho)$.

\emph{We have $\nu(\queC)=1$.} If $z\in\queC$, then $F_z(u)\le F_z(0)\le q$, so $A_z+F_z\le q$ by~\eqref{que:eq:A}, and $\Phi_t(z)\in\queC$ for all $t$. If $z\in\queS$ is arbitrary and $t\ge t_*$, then $d_z(t)\ge\rho$. All abandoned queues are then empty and $A_z\le q$, so again $\Phi_t(z)\in\queC$. Hence
\[
\nu(\queS\setminus\queC)=\queP(\Phi_T(Z)\notin\queC)\le\queP(Z\notin\queC,\ T<t_*)=(1-e^{-\lambda t_*})\,\nu(\queS\setminus\queC),
\]
and so $\nu(\queS\setminus\queC)=0$.

\emph{Positive bottleneck mass and finitely many positive entries.} Let $z\in\queC$ and $u>0$. Then $F_z(u)<q$: this is clear if $F_z(0)=0$, and otherwise $x_1>0$ and $F_z(u)<F_z(0)\le q$. So the integrand of $A_z(u)$ is positive on $(0,u]$, and $A_z(u)>0$. Hence $\Phi_t(z)$ has positive bottleneck mass for all $t>0$. Moreover, only entries $x_k$ with $k<\rho/d_z(t)$ can be larger than $d_z(t)$. Since $T>0$ almost surely, this proves the first statement of the theorem.

\emph{All numbers occur.} Let $N(z)$ be the number of positive entries of $\queR(z)$. If $Z\in\queC$ and $T\ge t_*$, then $N(\Phi_T(Z))=1$. So $\queP(N(Z)=1)\ge e^{-\lambda t_*}>0$. Now suppose that $\queP(N(Z)=k)>0$ for some $k\ge1$. Then there is $\queeps>0$ such that with positive probability $Z\in\queC$, $N(Z)=k$ and the smallest positive entry of $\queR(Z)$ is larger than $\queeps$. The time $T$ is independent of $Z$, and $\queP(0<T<\queeps)>0$. If both events happen, then $0<d_Z(T)\le T<\queeps$. So the $k$ positive entries remain positive, no other abandoned queue is positive, and the new queue is positive. Thus $N(\Phi_T(Z))=k+1$, and $\queP(N(Z)=k+1)>0$. By induction this holds for all $k$. Finally, $\queP(N(Z)\ge2)\ge\queP(N(Z)=2)>0$ and $\queP(N(Z)\ge2)\le1-\queP(N(Z)=1)<1$.\qed

\subsection{Proof of Theorem~\ref{que:thm:limit}: reduction to one lemma}
We define two random operations on states $(\eta,B)$. The operation $U$ replaces $B$ by a uniformly chosen vertex. In a \emph{step} $P$ we choose a pair $(i,j)$ uniformly from all $n^2$ ordered pairs of vertices. If $i=B$, then with probability $1-r$ nothing happens. Otherwise a particle moves from $i$ to $j$ if $\eta_i>0$ and $i\ne j$. The generator of the chain is
\[
\frac{n^2}{n-1}(P-I)+\mu_n(U-I),
\]
because a pair $(i,j)$ is chosen with probability $n^{-2}$. So $\pi_n$ is stationary if and only if
\[
\pi_n=\alpha_n\pi_nP+(1-\alpha_n)\pi_nU,\qquad \alpha_n=\Bigl(1+\frac{(n-1)\mu_n}{n^2}\Bigr)^{-1}.
\]
Iterating this equation we get $\pi_n=(1-\alpha_n)\sum_{k\ge0}\alpha_n^k\,\pi_nUP^k$. In words: take a stationary state, move the bottleneck, and then make $\sigma_n$ steps, where $\sigma_n$ is independent of everything else and $\queP(\sigma_n\ge k)=\alpha_n^k$. The result is again stationary.

For a state $s=(\eta,B)$ let $\omega(s)\in\queS$ be formed from $s$ as in Theorem~\ref{que:thm:limit}. The list $\queR(\omega(s))$ consists of all $\eta_i/n$ in decreasing order and of zeros. So $\Phi_t(\omega(s))$ does not depend on $B$.

\begin{lemma}\label{que:lem:epoch}
For every $L>0$ there is a constant $C$ that depends only on $r$, $\rho$ and $L$ such that the following holds. Let $n\ge2$, let $s=(\eta,B)$ be a state with $M$ particles, and let $0\le l\le Ln^2$. Then the state $s_l$ after $l$ steps $P$ from $s$ satisfies
\[
\queE\bigl|\omega(s_l)-\Phi_{l/n^2}(\omega(s))\bigr|\le C\Bigl(\Bigl(\frac{\eta_B}n\Bigr)^{1/2}+n^{-1/16}\Bigr).
\]
\end{lemma}

We first deduce Theorem~\ref{que:thm:limit}. Let $\nu_n$ be the law of $\omega_n$, and let $f\in C(\queS)$. Let $Z_n=\omega(s)$, where $s$ has the law $\pi_n$, and let $s_0=(\eta,B)$ be the state after the operation $U$. For given $\eta$, the mean of $\eta_B/n$ is $M/n^2\le\rho/n$. So Lemma~\ref{que:lem:epoch} and Jensen's inequality give
\begin{equation}\label{que:eq:unif}
\max_{l\le Ln^2}\queE\bigl|\omega(s_l)-\Phi_{l/n^2}(Z_n)\bigr|\longrightarrow0\qquad(n\to\infty)
\end{equation}
for every $L$. Let $\lambda_n=-n^2\log\alpha_n$. Since $(n-1)\mu_n\to\lambda$, we have $\lambda_n\to\lambda$. Let $T$ be exponentially distributed with rate $\lambda$ and independent of all steps. We may take $\sigma_n=\lfloor n^2\lambda T/\lambda_n\rfloor$, because then $\queP(\sigma_n\ge k)=e^{-\lambda_nk/n^2}=\alpha_n^k$. So $\nu_n(f)=\queE f(\omega(s_{\sigma_n}))$ and
\[
|\nu_n(f)-\nu_n(Kf)|\le\queE\bigl|f(\omega(s_{\sigma_n}))-f(\Phi_{\sigma_n/n^2}(Z_n))\bigr|+\queE\bigl|f(\Phi_{\sigma_n/n^2}(Z_n))-f(\Phi_T(Z_n))\bigr| .
\]
The function $f$ is bounded and uniformly continuous. By~\eqref{que:eq:unif}, the first term restricted to $\sigma_n\le Ln^2$ tends to $0$ for every $L$, and $\queP(\sigma_n>Ln^2)\to e^{-\lambda L}$, which is small for large $L$. In the second term $\sigma_n/n^2\to T$ almost surely, and $(z,t)\mapsto f(\Phi_t(z))$ is uniformly continuous on $\queS\times[0,L]$ for every $L$. So this term tends to $0$ by dominated convergence. Hence $\nu_n(f)-\nu_n(Kf)\to0$ for every $f\in C(\queS)$. We apply this to $f,Kf,\dots,K^{j-1}f$ and get $\nu_n(f)-\nu_n(K^jf)\to0$ for every fixed $j$. Since $\nu(f)=\nu(K^jf)$, \eqref{que:eq:osc} gives
\[
\limsup_{n\to\infty}|\nu_n(f)-\nu(f)|\le\queosc(K^jf)\le(1-\beta)^j\queosc(f).
\]
Let $j\to\infty$. This proves that $\omega_n$ converges in law to $\nu$. The second statement follows, because $(\eta_{(j)}/n)_{j\ge1}=\queR(\omega_n)$ and $\queR$ is continuous.\qed

\subsection{Proof of Lemma~\ref{que:lem:epoch}}
The idea is to follow a few observables whose mean changes by almost nothing, or in a favorable direction, in each step. The main one is the sum of the squares of the queues. It determines the arrival rate without any information on the small queues.

\emph{Notation.} Let $h=n^{-2}$. We write $\eta_i$ for the current occupancies, $Y_i=\eta_i/n$, and $x_i$ for the initial value of $Y_i$. The $x_i$ are the entries of $\queR(\omega(s))$ in a different order, up to zeros. So with $z=\omega(s)$ and without the index $z$,
\[
F(u)=\sum_{i=1}^n(x_i-u)_+,\qquad\text{and we put}\qquad G(u)=\frac12\sum_{i=1}^n(x_i-u)_+^2 ,
\]
so that $G'=-F$. Let $r_B=r$ and $r_i=1$ for $i\ne B$, let $e_i=1$ if $\eta_i>0$ and $e_i=0$ if $\eta_i=0$, and let $p=\frac1n\sum_ir_ie_i\in[0,1]$. We approximate the drained mass by a variable $H$. It starts at $0$ and increases by $h(1-p)$ in each step, where $p$ is computed before the step. So $0\le H\le lh\le L$ after $l$ steps.

We write $\Delta$ for the change of a quantity in one step and $\queEc$ for the conditional expectation given everything before this step. We write $C$ for constants that depend only on $r,\rho,L$ and may change, and $O(\cdot)$ is meant with such constants. The function $F$ is Lipschitz with constant $n$. By~\eqref{que:eq:A} the derivatives of $A$, $\tau$ and $G$ are Lipschitz with constant $n+\rho$. So for each $g\in\{A,\tau,G\}$
\begin{equation}\label{que:eq:taylor}
\Delta g(H)=h(1-p)\,g'(H)+O(h/n),
\end{equation}
since $nh^2=h/n$. In a step, vertex $i$ gains a particle with probability $\frac pn-\frac{r_ie_i}{n^2}$ and loses one with probability $\frac{r_ie_i}n-\frac{r_ie_i}{n^2}$. Hence
\begin{equation}\label{que:eq:Y}
\queEc\Delta Y_i=h(p-r_ie_i),\qquad \queEc(\Delta Y_i)^2=\frac hn(p+r_ie_i)+O(h/n^2).
\end{equation}

\emph{Step 1: the other vertices.} For $i\ne B$ let $D_i=Y_i-(x_i-H)_+$, and let $W=\sum_{i\ne B}D_i^4$. We claim that $\queEc\Delta W\le Ch/n$. Write $\Delta(x_i-H)_+=-\theta_ih(1-p)$ with $0\le\theta_i\le1$. By~\eqref{que:eq:Y},
\[
\queEc\Delta D_i=h\bigl[(1-e_i)-(1-\theta_i)(1-p)\bigr].
\]
If $e_i=0$, then $Y_i=0$ and $D_i\le0$. If $(1-\theta_i)(1-p)>0$, then $x_i-H<h$ and so $D_i>-h$. Therefore $D_i^3\,\queEc\Delta D_i\le h^4$. Moreover $|\Delta D_i|\le2/n$ and $\queEc(\Delta D_i)^2\le Ch/n$. We use the inequality $(D+\Delta)^4\le D^4+4D^3\Delta+8D^2\Delta^2+3\Delta^4$, which follows from $4D\Delta^3\le2D^2\Delta^2+2\Delta^4$, and get
\[
\queEc\Delta W\le\sum_{i\ne B}\Bigl(4h^4+\frac{Ch}n\,D_i^2+\frac{Ch}{n^3}\Bigr)\le\frac{Ch}n ,
\]
because $\sum D_i^2\le\sum Y_i^2+\sum x_i^2\le2\rho^2$. Since $W=0$ at the start and $lh\le L$, we have after $l$ steps
\begin{equation}\label{que:eq:W}
\queE W\le C/n .
\end{equation}

\emph{Step 2: the sum of squares.} Let $Q=\frac12\sum_{i\ne B}Y_i^2-G(H)$. Since $|Y_i^2-(x_i-H)_+^2|=|D_i|(Y_i+(x_i-H)_+)$ and $|D_i|\le W^{1/4}$, we have $|Q|\le\rho W^{1/4}+\frac12x_B^2$, and by~\eqref{que:eq:W}
\begin{equation}\label{que:eq:Q}
\queE|Q|\le C(x_B^2+n^{-1/4}).
\end{equation}
We compute the drift of $Q$. We have $Y_ie_i=Y_i$, $\sum_{i\ne B}Y_i=\rho-Y_B+O(1/n)$ and $\sum_{i\ne B}e_i=np+O(1)$. So~\eqref{que:eq:Y} gives
\[
\sum_{i\ne B}Y_i\,\queEc\Delta Y_i=-h(1-p)(\rho-Y_B)+O(h/n),\qquad
\frac12\sum_{i\ne B}\queEc(\Delta Y_i)^2=hp+O(h/n).
\]
With~\eqref{que:eq:taylor} for $g=G$ and with $F=F(H)$ we get
\begin{equation}\label{que:eq:dQ}
\queEc\Delta Q=h\bigl[p-(1-p)(\rho-Y_B-F)\bigr]+O(h/n)=h\bigl[1-(1-p)(1+\rho-F-Y_B)\bigr]+O(h/n).
\end{equation}
When $x_B$ is small, \eqref{que:eq:Q} and~\eqref{que:eq:dQ} suggest that the time average of $1-(1-p)(1+m)$ is small, where $m=\rho-F-Y_B$. The next two steps make use of this cancellation.

\emph{Step 3: the bottleneck.} Let $J=Y_B-A(H)$ and $V=J-bQ$. By~\eqref{que:eq:Y}, $\queEc\Delta Y_B=h(p-r+r(1-e_B))$. By~\eqref{que:eq:taylor} and~\eqref{que:eq:A}, $\Delta A(H)=hb(1-p)((q-F)_+-A)+O(h/n)$ with $A=A(H)$. We insert~\eqref{que:eq:dQ} and use $p-r-b=-(1-p)$ and $b(1+\rho)=1+bq$. Then
\begin{equation}\label{que:eq:dV}
\queEc\Delta V=h\bigl[r(1-e_B)-b(1-p)J-b(1-p)(F-q)_+\bigr]+O(h/n).
\end{equation}
The product of $J$ and the bracket in~\eqref{que:eq:dV} is at most $0$. Indeed, if $e_B=0$, then $J=-A\le0$, and if $F>q$, then $A=0$ by~\eqref{que:eq:A} and $J=Y_B\ge0$. The bracket and $V$ are bounded by $C$.

We also need $\queEc(\Delta V)^2\le Ch/n$. If the pair $(i,j)$ is chosen in a step, then $\frac12\sum_{k\ne B}Y_k^2$ changes by at most $(\eta_i+\eta_j+1)/n^2$. The mean of the square of this over all pairs is at most $3n^{-4}\bigl(\frac2n\sum_k\eta_k^2+1\bigr)\le Cn^{-3}=Ch/n$, since $\sum_k\eta_k^2\le\rho^2n^2$. The changes of $G(H)$ and $A(H)$ are $O(h)$, and $\queEc(\Delta Y_B)^2\le Ch/n$. This proves the bound, and also $\queEc(\Delta Q)^2\le Ch/n$.

Since $V=J-bQ$, it follows that
\[
\queEc\Delta(V^2)=2V\,\queEc\Delta V+\queEc(\Delta V)^2\le Ch\bigl(|Q|+\tfrac1n\bigr).
\]
At the start $J=x_B$ and $Q=-\frac12x_B^2$, so $V^2\le Cx_B^2$. We sum over the steps and use~\eqref{que:eq:Q}. This gives $\queE V^2\le C(x_B^2+n^{-1/4})$, and with~\eqref{que:eq:Q} again
\begin{equation}\label{que:eq:J}
\queE|J|\le C(x_B+n^{-1/8}).
\end{equation}

\emph{Step 4: the clock.} Let $\Theta=\tau(H)-lh+Q$ after $l$ steps. Since $\tau'=1+\rho-F-A$, \eqref{que:eq:taylor} and~\eqref{que:eq:dQ} give
\[
\queEc\Delta\Theta=h\bigl[(1-p)(1+\rho-F-A)-(1-p)(1+\rho-F-Y_B)\bigr]+O(h/n)=h(1-p)J+O(h/n).
\]
Also $|\Theta|\le C$ and $\queEc(\Delta\Theta)^2\le Ch/n$. So $\queEc\Delta(\Theta^2)\le Ch(|J|+\frac1n)$. At the start $\Theta=-\frac12x_B^2$. By~\eqref{que:eq:J}, $\queE\Theta^2\le C(x_B+n^{-1/8})$, and with~\eqref{que:eq:Q}
\begin{equation}\label{que:eq:clock}
\queE|\tau(H)-lh|\le C(x_B^{1/2}+n^{-1/16}).
\end{equation}

\emph{Conclusion.} Let $t=lh$ and $\delta=|H-d(t)|$ after $l$ steps. By~\eqref{que:eq:tau}, $\delta\le|\tau(H)-t|$. By~\eqref{que:eq:A}, $|A'|\le\rho$. So the bottleneck coordinates of $\omega(s_l)$ and $\Phi_t(\omega(s))$ differ by $|Y_B-A(d(t))|\le|J|+\rho\delta$. The other coordinates are, up to zeros, the decreasing rearrangements of two vectors indexed by the vertices. The first has the entries $Y_i$ for $i\ne B$ and $0$ for $i=B$, and the second has the entries $(x_i-d(t))_+$. For $i\ne B$ these entries differ by at most $W^{1/4}+\delta$, and for $i=B$ by at most $x_B$. If two vectors differ by at most $\queeps$ in each entry, then so do their decreasing rearrangements, because the $k$ largest entries of one vector correspond to $k$ entries of the other that are smaller by at most $\queeps$. Hence
\[
\bigl|\omega(s_l)-\Phi_t(\omega(s))\bigr|\le|J|+W^{1/4}+x_B+(1+\rho)\delta ,
\]
and the lemma follows from~\eqref{que:eq:W}, \eqref{que:eq:J} and~\eqref{que:eq:clock}.\qed

\subsection{Limits}
Theorem~\ref{que:thm:law} determines $\nu$ by an equation, not by a formula for its distribution. We give no rate of convergence in Theorem~\ref{que:thm:limit}. The convergence is coordinatewise, so we do not claim that the total mass of the large queues converges. Under a coupling with almost sure coordinatewise convergence, on the event that a coordinate of the limit is zero, the corresponding queue has $o(n)$ particles. It need not be empty, and we say nothing about the distribution of the small queues. The proof uses the complete graph, the uniform choice of the new bottleneck and the constant service rates. We do not treat densities $\rho\le r/(1-r)$ or the cases $n\mu_n\to0$ and $n\mu_n\to\infty$, and we do not prove convergence of the process in time.

\subsection{Earlier work}
Without a bottleneck, the model is the mean-field zero-range process with constant rate, up to the convention that a particle may also return to its own site. For that process, Merle and Salez~\cite[Proposition~4]{que:MS19} proved that large queues shrink at the speed $1/(1+m)$, uniformly on bounded time intervals after scaling. Hermon and Salez~\cite[Theorem~3]{que:HS20} extended this to bounded nondecreasing rates that are the same at all sites. So the rule for the abandoned queues is theirs. Lemma~\ref{que:lem:epoch} adds one slow vertex, with a different proof. The growth of the second moment of the occupation numbers was used before to study coarsening in zero-range processes with other rates~\cite[(33)--(36)]{que:JG16}. Theorem~\ref{que:thm:law} is of a well-known kind. The laws of $\Phi_T$ form a Markov kernel, and we use the standard argument of Doeblin; Diaconis and Freedman~\cite[Theorem~1]{que:DF99} give a general theorem for iterated random maps that contract on average. Stationary states with several large queues are known for other reasons: Schwarzkopf, Evans and Mukamel~\cite{que:SEM08} found them for hopping rates that increase again at large occupation numbers. Hirschberg, Mukamel and Sch\"utz~\cite{que:HMS09,que:HMS12} studied zero-range processes with memory. In one dimension with nearest-neighbor hopping they found a condensate that drifts and is spread over two neighboring sites. There the motion comes from the dynamics of the particles, while here the bottleneck is moved from outside.
\section{Random networks with very long links}\label{lnk:sec:joint}

\subsection{The question}\label{lnk:question}
Let $d\ge1$. An \emph{interaction} is a function $J\colon\lnkZ^d\to[0,\infty)$ with $J(0)=0$, $J(-x)=J(x)$ and $\sum_xJ(x)<\infty$. In \emph{long-range percolation} with parameter $\beta\ge0$, each edge $\{x,y\}$ with $x\ne y$ in $\lnkZ^d$ is open with probability $p_\beta(x,y)=1-e^{-\beta J(x-y)}$, independently of the others. We write $\lnkP_\beta$ and $\lnkE_\beta$ for probabilities and expectations, $K_x$ for the cluster of $x$ (the vertices that can be reached from $x$ along open edges), $K=K_0$, and
\[
\chi(\beta)=\lnkE_\beta|K|,\qquad \lnkbc=\inf\{\beta\ge0:\lnkP_\beta(|K|=\infty)>0\}.
\]
If $\chi(\beta)<\infty$, let $\lnkQ_\beta(E)=\lnkE_\beta\bigl[|K|\lnkone_E\bigr]/\chi(\beta)$ be the law biased by the size of the cluster. A \emph{susceptibility limit} is a weak limit $\mu$, in the product topology on the set of configurations, of $\lnkQ_{\beta_n}$ for some sequence $\beta_n<\lnkbc$ with $\beta_n\to\lnkbc$. This is one way to define an ``incipient infinite cluster'', a critical cluster that is conditioned to be infinite.

If $K$ is infinite and all degrees are finite, let $X$ be the simple random walk on $K$ with rate one: it starts at $0$, waits for an exponential time of mean $1$, jumps to a uniformly chosen neighbor, and so on. Let $p_t(0,0)$ be the probability, for a fixed configuration, that $X_t=0$. The \emph{spectral dimension} is $-2\lim_{t\to\infty}\log p_t(0,0)/\log t$.

Question math-11 of After42~\cite{a42:Nie} (\url{https://after42.org/questions.html#q=math-11}) is about the kernel
\begin{equation}\label{lnk:eq:kernel}
J(x)=\|x\|^{-d-\alpha}\quad(x\ne0),\qquad J(0)=0,
\end{equation}
with the Euclidean norm, $0<\alpha<2$ and $d>3\alpha$. It asks whether there are susceptibility limits that are supported on configurations with finite degrees and infinite $K$, and whether every such limit satisfies $p_t(0,0)=t^{-2/3+o(1)}$ almost surely, so that the spectral dimension is $4/3$. The point is that the scaling of critical clusters in space depends on $\alpha$, while the exponent of the walk should not.

The value $4/3$ was conjectured by Alexander and Orbach~\cite{lnkAO82} for critical percolation clusters. Kozma and Nachmias~\cite{lnkKN09} proved it for finite-range percolation in high dimensions. Heydenreich, van der Hofstad and Hulshof~\cite{lnkHHH14a} study models in which the edge $\{x,y\}$ is open with probability $pD(x-y)$, where $D$ is a fixed symmetric function with $\sum_xD(x)=1$ and $p$ is the parameter. They proved the conjecture for the susceptibility limit, as $p$ increases to its critical value, of such models that satisfy a triangle condition with a sufficiently small parameter. These include the long-range models in which $D(x)$ is proportional to $\max(|x|/\ell,1)^{-d-\alpha}$, with $d>3\min(\alpha,2)$, $\alpha\ne2$ and a large constant $\ell$. The kernel~\eqref{lnk:eq:kernel} has no such constant, and in our model the parameter enters through $1-e^{-\beta J(x-y)}$ instead.

\emph{Related work in preparation.} The preprint~\cite{lnkBRH26} of Blanc-Renaudie and Hutchcroft cites, as reference~73, a paper in preparation by T.~Hutchcroft and L.~Reeves, ``The intrinsic geometry of critical long-range percolation clusters at and above the upper critical dimension''. Remark~1.1 there says that analogues of several main theorems of~\cite{lnkBRH26} have been established for long-range percolation in two preprints of Hutchcroft, and it adds ``see also the forthcoming work'' with this reference. It does not say what the paper will prove, and we found no public version. The title suggests that it covers the case $d>3\alpha$, and it may contain results like ours. That work was under way before ours. We found the reference only after the question had been chosen, and we make no claim of priority.

\subsection{The answer}
The answer to the whole question is yes, if ``supported on'' means ``has probability one'' (see Remark~\ref{lnk:rem:support} for the other reading). The condition $\alpha<2$ is not needed. In plain words: very long links change how the cluster lies in space, but a random walker on it returns to its starting point with the same exponent $2/3$ that is known from finite-range models. The reason is that a susceptibility limit has only about $r^2$ vertices within $r$ steps of the origin, and that only about $r$ edges in the first $r/2$ levels lead on to distance $r$. Both facts follow from one bound on the size of critical clusters,
\begin{equation}\label{lnk:eq:tail}
\lnkP_{\lnkbc}(|K|\ge n)\le T\,n^{-1/2}\qquad\text{for all integers }n\ge1,
\end{equation}
with a constant $T$. The lengths of the edges play no role in this step. For the kernel~\eqref{lnk:eq:kernel} with $d>3\alpha$ the bound is a theorem of Hutchcroft~\cite{lnkHut25}.

We now state this precisely. A configuration is \emph{locally finite} if all its degrees are finite. In such a configuration let $B_r$ and $S_r$ be the sets of vertices at graph distance at most $r$ and exactly $r$ from $0$, where distances are measured along open edges. Such radii, and the stages $m$ and $j$ below, are always nonnegative integers. Let $V_r=\sum_{x\in B_r}\deg(x)$ and
\[
\frac1{\lnkres_r}=\min\{\lnken(f):f\colon\lnkZ^d\to\lnkR,\ f(0)=1,\ f=0\text{ outside }B_r\},\qquad \lnken(f)=\sum_{\{x,y\}\text{ open}}(f(x)-f(y))^2 .
\]
So $\lnkres_r$ is the effective resistance between $0$ and the complement of $B_r$ if every open edge is a unit resistor ($\lnkres_r=\infty$ if the minimum is $0$). The minimum is attained: replacing $f$ by $\min(\max(f,0),1)$ does not increase $\lnken(f)$, and $\lnken$ is continuous on the compact cube of the functions $f$ with values in $[0,1]$, since only the values on the finite set $B_r$ are free. For an integer $m\ge1$ we call an event or a nonnegative function \emph{$m$-local} if for locally finite configurations it is determined by the set of open edges that have an endpoint in $B_{m-1}$. For example, $S_m$ is $m$-local, and $V_r$ and $\lnkres_r$ are $(r+1)$-local.

\begin{lnkthm}\label{lnk:thm:limits}
Let $J$ be an interaction with $0<\lnkbc<\infty$.
\begin{enumerate}
\item[(i)] $1\le\chi(\beta)<\infty$ for $0\le\beta<\lnkbc$.
\item[(ii)] Every sequence $\beta_n<\lnkbc$ with $\beta_n\to\lnkbc$ has a subsequence along which $\lnkQ_{\beta_n}$ converges weakly. In particular, susceptibility limits exist.
\item[(iii)] Under every susceptibility limit, almost surely all degrees are finite and $K$ is infinite.
\item[(iv)] $\mu(E)\le\lnkE_{\lnkbc}\bigl[|S_m|\lnkone_E\bigr]$ for every susceptibility limit $\mu$, every integer $m\ge1$ and every $m$-local event $E$.
\end{enumerate}
\end{lnkthm}

\begin{lnkthm}\label{lnk:thm:geometry}
Let $J$ be an interaction with $0<\lnkbc<\infty$ that satisfies~\eqref{lnk:eq:tail}. There is a constant $C$ such that for every susceptibility limit $\mu$, every integer $r\ge1$ and every real $L\ge1$
\[
\mu\bigl(r^2/L\le V_r\le Lr^2\bigr)\ge1-\frac CL,\qquad \mu\bigl(\lnkres_r\ge r/L\bigr)\ge1-\frac C{\sqrt L}.
\]
\end{lnkthm}

\begin{lnkthm}\label{lnk:thm:walk}
Let $J$ and $\mu$ be as in Theorem~\ref{lnk:thm:geometry}. For $\mu$-almost every configuration, $0<p_t(0,0)\le1$ for all $t\ge0$, and there are $C>0$ and $t_0>1$, which may depend on the configuration, such that
\[
\frac{t^{-2/3}}{C(\log t)^{17}}\le p_t(0,0)\le C\,t^{-2/3}(\log t)^3\qquad\text{for all }t\ge t_0 .
\]
In particular, $\log p_t(0,0)/\log t\to-2/3$, and the spectral dimension is $4/3$.
\end{lnkthm}

\begin{lnkthm}\label{lnk:thm:exact}
Let $d\ge1$ be an integer, let $\alpha>0$ with $d>3\alpha$, and let $J$ be the kernel~\eqref{lnk:eq:kernel}. Then $J$ is an interaction, $0<\lnkbc<\infty$, and~\eqref{lnk:eq:tail} holds. Susceptibility limits exist, and under every susceptibility limit $\mu$, almost surely all degrees are finite, $K$ is infinite and the spectral dimension is $4/3$. Moreover, every finite set $F$ of edges satisfies $\mu(\text{all edges in $F$ are open})\ge\prod_{e\in F}p_{\lnkbc}(e)>0$.
\end{lnkthm}

In Theorem~\ref{lnk:thm:exact}, the facts that $0<\lnkbc<\infty$ and that~\eqref{lnk:eq:tail} holds are known, and we quote them.

\begin{lnkrem}\label{lnk:rem:support}
By the last statement of Theorem~\ref{lnk:thm:exact}, every neighborhood of the configuration in which all edges are open has positive measure. So this configuration, which has infinite degrees, lies in the closed topological support of every susceptibility limit. If ``supported on'' referred to the closed support, no limit would qualify.
\end{lnkrem}

\subsection{Proof of Theorem~\ref{lnk:thm:limits}}
Let $M=\sum_{x\ne0}p_{\lnkbc}(0,x)\le\lnkbc\sum_xJ(x)<\infty$. This is the mean degree at $\lnkbc$, so configurations are locally finite almost surely under $\lnkP_\beta$ for $\beta\le\lnkbc$.

\emph{Parts (i) and (ii).} Clearly $|K|\ge1$. Duminil-Copin and Tassion~\cite[Theorem~1.1 and Proposition~1.2]{lnkDCT16} proved that $\chi(\beta)<\infty$ for $\beta<\lnkbc$ and that $\chi(\lnkbc)=\infty$. The space of configurations is compact and metrizable, so every sequence of probability measures on it has a weakly convergent subsequence.

We also need that $\chi(\beta)\to\infty$ as $\beta\uparrow\lnkbc$. Take independent uniform variables $U_e\in[0,1]$ and let $e$ be open at $\beta$ if $U_e<p_\beta(e)$. A finite path that is open at $\lnkbc$ is open at all $\beta<\lnkbc$ close to $\lnkbc$. So $\lnkP_\beta(x\in K)\uparrow\lnkP_{\lnkbc}(x\in K)$ for every $x$, and the claim follows by monotone convergence.

\emph{Finite degrees.} Let $\beta<\lnkbc$ and $e=\{x,y\}$. If $e$ is open, then $K$ is contained in the union of the clusters of $0$, $x$ and $y$ in the configuration without $e$. This configuration is independent of the state of $e$, and each of the three clusters has mean size at most $\chi(\beta)$. Hence
\begin{equation}\label{lnk:eq:edge}
\lnkQ_\beta(e\text{ open})\le3p_\beta(e)\le3p_{\lnkbc}(e).
\end{equation}
Let $\mu$ be the weak limit of $\lnkQ_{\beta_n}$. The event in~\eqref{lnk:eq:edge} depends on one edge, so $\mu(e\text{ open})\le3p_{\lnkbc}(e)$. Every vertex has mean degree at most $3M$ under $\mu$, and so all degrees are finite almost surely.

\emph{Records.} The \emph{record} of a locally finite configuration at stage $m\ge1$ is the pair $(I,O)$, where $I=B_{m-1}$ and $O$ is the set of open edges with an endpoint in $I$. Both sets are finite, so there are countably many records. The record determines $S_m$ and all earlier records. Fix a possible record $(I,O)$ and let $D$ be the event that it occurs. Then $D$ is the event that among the edges with an endpoint in $I$ exactly those in $O$ are open, because the sets $B_0,\dots,B_{m-1}$ are found by looking only at such edges. Consequently, given $D$, the edges without an endpoint in $I$ are still independent under $\lnkP_\beta$ and have their original probabilities.

The event $D$ may prescribe infinitely many edges. For a finite set $F\supseteq O$ of edges with an endpoint in $I$, let $D_F\supseteq D$ be the event that among the edges in $F$ exactly those in $O$ are open. By~\eqref{lnk:eq:edge}, the probabilities of $D_F$ and $D$ under $\lnkQ_{\beta_n}$, $\mu$, $\lnkP_{\beta_n}$ and $\lnkP_{\lnkbc}$ differ by at most $3\sum p_{\lnkbc}(e)$, where the sum is over the edges $e\notin F$ with an endpoint in $I$. This is small if $F$ is large, since $I$ is finite and $M<\infty$. As $D_F$ depends on finitely many edges, it follows that
\begin{equation}\label{lnk:eq:conv}
\lnkQ_{\beta_n}(D)\to\mu(D),\qquad \lnkP_{\beta_n}(D)\to\lnkP_{\lnkbc}(D).
\end{equation}

\emph{Part (iv).} Let $\beta<\lnkbc$. On $D$, let $x\in K\setminus I$ and follow an open path from $0$ to $x$. After its last vertex in $I$ comes a vertex of $S_m$, and from there on the path uses no edge with an endpoint in $I$. Given $D$, the expected number of vertices that can be reached in this way from a given $y\in S_m$ is at most $\chi(\beta)$. So
\[
\lnkQ_\beta(D)=\frac1{\chi(\beta)}\sum_x\lnkP_\beta(D\cap\{x\in K\})\le\lnkP_\beta(D)\Bigl(\frac{|I|}{\chi(\beta)}+|S_m|\Bigr).
\]
By~\eqref{lnk:eq:conv} and $\chi(\beta_n)\to\infty$ we get $\mu(D)\le|S_m|\,\lnkP_{\lnkbc}(D)$. On locally finite configurations, an $m$-local event is a disjoint union of such events $D$. Summation proves (iv).

\emph{Infinite cluster.} The event $\{S_m=\varnothing\}$ is $m$-local, so it has $\mu$-probability $0$ by (iv). Hence all $S_m$ are nonempty almost surely, and $K$ is infinite.\qed

\medskip
An $m$-local event is $j$-local for all $j\ge m$. If $Z\ge0$ is $m$-local, we can therefore sum the inequality $\mu(D)\le|S_j|\lnkP_{\lnkbc}(D)$ over records at stage $j$ and take the average over $j=m,\dots,2m-1$. This gives
\begin{equation}\label{lnk:eq:avg}
\lnkE_\mu Z\le\frac1m\,\lnkE_{\lnkbc}\bigl[|B_{2m}|\,Z\bigr].
\end{equation}

\subsection{Critical clusters}
From now on we assume~\eqref{lnk:eq:tail}, where we may take $T\ge1$ to be an integer. We write $\lnkP=\lnkP_{\lnkbc}$, $\lnkE=\lnkE_{\lnkbc}$ and $b(r)=\lnkE|B_r|$. By counting paths, $b(r)\le\sum_{k\le r}M^k<\infty$. A function of the configuration is \emph{increasing} if it does not decrease when edges are opened. For a configuration $\omega$ and a set $\gamma$ of edges, $\omega\cup\gamma$ is the configuration in which the edges of $\gamma$ are opened as well.

\begin{lnklem}\label{lnk:lem:select}
Let $\gamma_1,\gamma_2,\dots$ be finite sets of edges, let $A$ be the event that all edges of at least one $\gamma_i$ are open, and let $f\ge0$ be increasing. If $\lnkE f(\omega\cup\gamma_i)\le a$ for all $i$, then $\lnkE[f\lnkone_A]\le a\,\lnkP(A)$.
\end{lnklem}

\begin{proof}
Let $A_i$ be the event that $\gamma_i$ is open and $\gamma_1,\dots,\gamma_{i-1}$ are not. On $\{\gamma_i\text{ open}\}$ we have $\omega=\omega\cup\gamma_i$. So $f=f(\omega\cup\gamma_i)$ there, and $A_i$ occurs if and only if none of $\gamma_1,\dots,\gamma_{i-1}$ is open in $\omega\cup\gamma_i$. Both depend only on the edges outside $\gamma_i$. The first is increasing in these edges and the second is a decreasing event. By independence and Harris's inequality~\cite{lnkHar60}, $\lnkE[f\lnkone_{A_i}]\le a\,\lnkP(A_i)$. Sum over $i$.
\end{proof}

\begin{lnklem}\label{lnk:lem:intrinsic}
Let $B=32T^2$ and $G=81(T+1)^3$. For all integers $r,s\ge1$:
\begin{enumerate}
\item[(a)] $b(r)\le Br$;
\item[(b)] $\lnkE\bigl[|B_s||B_r|\bigr]\le(r+1)\,b(s)\,b(r)$;
\item[(c)] $\lnkE V_r\le2M\,b(r)$ and $\lnkE\bigl[|B_s|V_r\bigr]\le2(r+2)M\,b(s)\,b(r)$;
\item[(d)] $\Gamma(r)\le G/r$, where $\Gamma(r)$ is the supremum of $\lnkP(v\text{ has a vertex at distance exactly $r$ in }\omega\setminus A)$ over all vertices $v$ and all deterministic sets $A$ of edges, and $\omega\setminus A$ is the configuration with the edges of $A$ closed.
\end{enumerate}
\end{lnklem}

\begin{proof}
Let $\gamma$ be the edge set of a path that starts at $0$, and let $W$ be its set of vertices. Follow a path in $\omega\cup\gamma$ that starts at $0$. After its last visit to $W$ it uses only edges that are open in $\omega$. So with $B_s(v)$ for the ball around $v$ in $\omega$,
\begin{equation}\label{lnk:eq:union}
K(\omega\cup\gamma)\subseteq\bigcup_{v\in W}K_v(\omega),\qquad B_s(\omega\cup\gamma)\subseteq\bigcup_{v\in W}B_s(v).
\end{equation}

(a) Let $N\ge1$ be an integer. By~\eqref{lnk:eq:tail}, $\lnkE\min(|K|,N)=\sum_{n=1}^N\lnkP(|K|\ge n)\le2T\sqrt N$. Fix a vertex $z$ and apply Lemma~\ref{lnk:lem:select} to $f=\min(|K|,N)$ and the simple paths from $0$ to $z$ with at most $r$ edges, so that $A=\{z\in B_r\}$. By~\eqref{lnk:eq:union} we can take $a=2T(r+1)\sqrt N$. Summing over $z$ we get $\lnkE\bigl[\min(|K|,N)\,|B_r|\bigr]\le2T(r+1)\sqrt N\,b(r)$, and hence
\[
\lnkE\bigl[|B_r|\lnkone_{|K|\ge N}\bigr]\le\frac{2T(r+1)}{\sqrt N}\,b(r)=\tfrac12b(r)\qquad\text{for }N=16T^2(r+1)^2 .
\]
On $\{|K|<N\}$ we have $|B_r|\le\min(|K|,N)$. So $b(r)\le\frac12b(r)+2T\sqrt N$, and $b(r)\le16T^2(r+1)\le Br$, because $b(r)<\infty$.

(b) Apply Lemma~\ref{lnk:lem:select} to $f=|B_s|$ and the same paths. By~\eqref{lnk:eq:union} we can take $a=(r+1)b(s)$. Sum over $z$.

(c) If an open edge $e$ has an endpoint in $B_r$, then its endpoint that is closer to $0$ (either one, if the distances are equal) lies in $B_r(\omega\setminus e)$, because a shortest path to it does not use $e$. The edge $e$ contributes at most $2$ to $V_r$. So
\begin{equation}\label{lnk:eq:V}
V_r\le2\sum_{(u,v)}\lnkone\{e=\{u,v\}\text{ is open and }u\in B_r(\omega\setminus e)\},
\end{equation}
where the sum is over ordered pairs $u\neq v$. The event in~\eqref{lnk:eq:V} has probability at most $p_{\lnkbc}(e)\,\lnkP(u\in B_r)$. Summing over $v$ and then over $u$ gives the first bound. For the second one, apply Lemma~\ref{lnk:lem:select} to $f=|B_s|$ and the sets $\gamma\cup\{e\}$, where $\gamma$ runs through the simple paths from $0$ to $u$ with at most $r$ edges that do not use $e$. Then $A$ is the event in~\eqref{lnk:eq:V}. The inclusion~\eqref{lnk:eq:union} holds for $\gamma\cup\{e\}$ with $W$ replaced by $W\cup\{v\}$, for the same reason. So we can take $a=(r+2)b(s)$, and we sum as before.

(d) A shortest path to a vertex at distance $r$ contains vertices at all smaller distances, so $\Gamma$ is nonincreasing. We claim that for $m\ge1$ and $\delta>0$
\begin{equation}\label{lnk:eq:rec}
\Gamma(3m)\le\frac T{\sqrt\delta\,m}+\delta m\,\Gamma(m)^2 .
\end{equation}
Let $A$ be given. By translation invariance we may take $v=0$. All sets below refer to $\omega\setminus A$. Closing edges does not enlarge $K$, so $\lnkP(|K|>\delta m^2)\le T/(\sqrt\delta\,m)$ by~\eqref{lnk:eq:tail}. Suppose that $S_{3m}\ne\varnothing$ and $|K|\le\delta m^2$. The $m+1$ disjoint sets $S_m,\dots,S_{2m}$ are nonempty, so one of them has at most $\delta m$ elements. Let $S_j$ be the first such set. Whether a given $j$ is the first level in $[m,2m]$ with $1\le|S_j|\le\delta m$ is determined by the record at stage $j$. If there is such a $j$, then $S_m\ne\varnothing$, which has probability at most $\Gamma(m)$. Given the record at stage $j$, a shortest path to $S_{3m}$ leads from some $y\in S_j$ to some $w\in S_{3m}$ without edges that have an endpoint in $B_{j-1}$. If these edges are removed, then $y$ and $w$ are still connected, and their distance is at least $3m-j\ge m$. So $y$ then has a vertex at distance exactly $m$. The remaining edges are independent of the record, so for each $y$ this has conditional probability at most $\Gamma(m)$. The sum over the at most $\delta m$ vertices $y$ proves~\eqref{lnk:eq:rec}.

Let $H=3(T+1)$ and $\delta=H^{-4}$. If $\Gamma(m)\le H^3/m$, then~\eqref{lnk:eq:rec} gives $\Gamma(3m)\le(T+1)H^2/m=H^3/(3m)$. Since $\Gamma(1)\le1\le H^3$, we get $\Gamma(3^i)\le H^3/3^i$ for all $i\ge0$ by induction. If $3^i\le r<3^{i+1}$, then $\Gamma(r)\le\Gamma(3^i)\le3H^3/r=G/r$.
\end{proof}

\subsection{Proof of Theorem~\ref{lnk:thm:geometry}}
Let $\mu$ be a susceptibility limit. By Theorem~\ref{lnk:thm:limits} we may assume that the configuration is locally finite and $K$ is infinite. We prove the theorem with a constant $C$ that depends only on $T$ and $M$.

\emph{Volume, upper bound.} The function $V_r$ is $(r+1)$-local. By~\eqref{lnk:eq:avg} with $m=r+1$ and by Lemma~\ref{lnk:lem:intrinsic}(a) and~(c),
\[
\lnkE_\mu V_r\le\frac{2(r+2)}{r+1}\,M\,b(2r+2)\,b(r)\le4(r+2)MB^2r\le12MB^2r^2 .
\]
By Markov's inequality, $\mu(V_r>Lr^2)\le12MB^2/L$.

\emph{Volume, lower bound.} Since $K$ is infinite, all its vertices have degree at least $1$ and $V_r\ge|B_r|$. Suppose that $V_r<r^2/L$. There are more than $r/2$ integers $j$ with $\lceil r/2\rceil\le j\le r$, and the corresponding sets $S_j$ are disjoint and nonempty. So one of them has at most $2r/L$ elements. Let $E_j$ be the event that $S_j$ is the first of them with $1\le|S_j|\le2r/L$. It is $j$-local, and Theorem~\ref{lnk:thm:limits}(iv) gives $\mu(E_j)\le(2r/L)\lnkP(E_j)$. The events $E_j$ are disjoint and imply that $S_{\lceil r/2\rceil}\neq\varnothing$. Hence
\[
\mu(V_r<r^2/L)\le\frac{2r}L\,\Gamma(\lceil r/2\rceil)\le\frac{4G}L .
\]

\emph{Resistance.} Let $m=\lceil r/2\rceil$ and $R=2m$, so that $r\le R\le2r$ and $R-1\le r$. For $1\le j\le m$ let $\Pi_j$ be the set of open edges $\{u,v\}$ with $u\in S_{j-1}$ and $v\in S_j$ for which there is an open path from $v$ to $S_R$ that avoids $B_{j-1}$. Let $\Lambda=\sum_{j=1}^m|\Pi_j|$. A path from $v$ to $S_R$ can be stopped at its first vertex in $S_R$. Before that it stays in $B_{R-1}$. So $\Lambda$ is $R$-local. We need three facts.

\emph{Fact A: every open path from $0$ to $S_R$ contains an edge of each $\Pi_j$.} Stop it at its first vertex in $S_R$. The step after its last vertex in $B_{j-1}$ goes from $S_{j-1}$ to $S_j$, and the rest of the path avoids $B_{j-1}$.

\emph{Fact B: $\lnkE\Lambda\le2GMB$.} Given the record at stage $j$, the open edges between $S_{j-1}$ and $S_j$ are known. Let $\{u,v\}$ be one of them, with $v\in S_j$. If it belongs to $\Pi_j$, then $v$ is connected to some $w\in S_R$ without edges that have an endpoint in $B_{j-1}$. As in the proof of Lemma~\ref{lnk:lem:intrinsic}(d), the distance of $v$ and $w$ is at least $R-j\ge m$, and this has conditional probability at most $\Gamma(m)\le G/m$. The number of open edges between consecutive levels up to level $m$ is at most $V_m$. So $\lnkE\Lambda\le(G/m)\,\lnkE V_m\le(G/m)\cdot2MBm$.

\emph{Fact C: $1/\lnkres_r\le\Lambda/m^2$.} Let $D_j$ be the set of vertices that are connected to $0$ after the edges of $\Pi_j$ have been closed. By Fact~A it contains no vertex of $S_R$, so $D_j\subseteq B_{R-1}\subseteq B_r$. Let $f=\frac1m\sum_{j=1}^m\lnkone_{D_j}$. Then $f(0)=1$ and $f=0$ outside $B_r$. An open edge with exactly one endpoint in $D_j$ belongs to $\Pi_j$. The sets $\Pi_j$ are disjoint, because an edge of $\Pi_j$ joins the levels $j-1$ and $j$. So $f$ changes by at most $1/m$ along an open edge, and only along the $\Lambda$ edges in $\bigcup_j\Pi_j$. Hence $\lnken(f)\le\Lambda/m^2$.

By Fact~C, $\lnkres_r<r/L$ implies the event $E=\{\Lambda>Lm^2/r\}$. By Fact~B, Markov's inequality and $m\ge r/2$, $\lnkP(E)\le8GMB/(Lr)$. The event $E$ is $R$-local. We use~\eqref{lnk:eq:avg}, the Cauchy--Schwarz inequality, and the bound $\lnkE|B_{2R}|^2\le(2R+1)\,b(2R)^2\le12B^2R^3$ from Lemma~\ref{lnk:lem:intrinsic}, and get
\[
\mu(E)\le\frac1R\,\lnkE\bigl[|B_{2R}|\lnkone_E\bigr]\le\frac1R\bigl(12B^2R^3\,\lnkP(E)\bigr)^{1/2}\le\Bigl(\frac{192\,GMB^3}L\Bigr)^{1/2}.
\]
This completes the proof.\qed

\subsection{Proof of Theorem~\ref{lnk:thm:walk}}
We apply Theorem~\ref{lnk:thm:geometry} to $r=2^k$ and $L=k^3$ for $k\ge1$. The exceptional probabilities are at most $2Ck^{-3/2}$, and their sum is finite. By the Borel--Cantelli lemma, for $\mu$-almost every configuration there is a $k_0$ such that for all $k\ge k_0$ and $r=2^k$
\begin{equation}\label{lnk:eq:good}
\frac{r^2}{k^3}\le V_r\le k^3r^2,\qquad \frac1{\lnkres_r}\le\frac{k^3}r .
\end{equation}
Fix such a configuration that is also locally finite with $K$ infinite.

\emph{The walk.} Let $\pi(x)=\deg(x)\ge1$ for $x\in K$, and let $\langle f,g\rangle=\sum_{x\in K}\pi(x)f(x)g(x)$ be the inner product of the real space $\ell^2(\pi)$. Let $Qf(x)$ be the average of $f$ over the neighbors of $x$. Then $\langle f,Qg\rangle=\sum f(x)g(y)$, where the sum is over ordered pairs $(x,y)$ of neighbors. So $Q$ is symmetric. It is a contraction, since $\|Qf\|^2\le\sum_x\sum_{y\sim x}f(y)^2=\|f\|^2$. Hence $\Delta=1-Q$ is bounded and symmetric, and $\langle f,\Delta f\rangle=\lnken(f)\ge0$. The number of jumps of $X$ up to time $t$ has the Poisson distribution with mean $t$, so with $h=\lnkone_{\{0\}}/\pi(0)$
\[
p_t(0,0)=e^{-t}\sum_{n\ge0}\frac{t^n}{n!}\,(Q^n\lnkone_{\{0\}})(0)=\pi(0)\,q(t),\qquad q(t)=\langle h,e^{-t\Delta}h\rangle=\|e^{-t\Delta/2}h\|^2 .
\]
In particular $e^{-t}\le p_t(0,0)\le1$, and $q$ is nonincreasing, since $e^{-s\Delta}$ is a contraction for $s\ge0$.

\emph{The Laplace transform.} For $s>0$ let $g(s)=\int_0^\infty e^{-su}q(u)\,du=\langle h,w\rangle=w(0)$ with $w=(s+\Delta)^{-1}h$. If $f\in\ell^2(\pi)$ and $f(0)=1$, then $1=\langle f,h\rangle=\langle f,(s+\Delta)w\rangle$. By the Cauchy--Schwarz inequality for the form $\langle\cdot,(s+\Delta)\cdot\rangle$,
\begin{equation}\label{lnk:eq:var}
\frac1{g(s)}=\min\bigl\{\lnken(f)+s\|f\|^2:f\in\ell^2(\pi),\ f(0)=1\bigr\},
\end{equation}
with equality for $f=w/w(0)$. We bound~\eqref{lnk:eq:var} from both sides for $r=2^k$ with $k\ge k_0$. For the upper bound we take the minimizer $f$ in the definition of $1/\lnkres_r$. Replacing $f$ by $\min(\max(f,0),1)$ does not increase $\lnken(f)$, so we may assume $0\le f\le1$. Then $\|f\|^2\le V_r$. For the lower bound, let $f(0)=1$. Either $\lnken(f)\ge1/(4r)$, or the Cauchy--Schwarz inequality along a shortest path gives $|f(x)-1|\le(r\lnken(f))^{1/2}<\frac12$ for all $x\in B_r$, and then $\|f\|^2\ge V_r/4$. With~\eqref{lnk:eq:good},
\[
\min\Bigl\{\frac1{4r},\frac{sr^2}{4k^3}\Bigr\}\le\frac1{g(s)}\le\frac{k^3}r+s\,k^3r^2 .
\]
For large $t$ let $s=1/t$ and choose $k$ with $r=2^k\le t^{1/3}<2r$. Then $1/(8r)<sr^2\le1/r$ and $k\le\log t$, so $r/(2k^3)\le g(1/t)\le32k^3r$ and
\begin{equation}\label{lnk:eq:green}
\frac{t^{1/3}}{4(\log t)^3}\le g(1/t)\le32\,t^{1/3}(\log t)^3\qquad\text{for all large }t .
\end{equation}

\emph{From $g$ to $q$.} Since $q$ is nonincreasing, $g(1/t)\ge\int_0^te^{-u/t}q(u)\,du\ge t\,q(t)/e$, and~\eqref{lnk:eq:green} gives $q(t)\le32e\,t^{-2/3}(\log t)^3$. For the lower bound let $t'=t(\log t)^{21}$. We split the integral for $g(1/t')$ at $t$ and use $1\le e\cdot e^{-u/t}$ for $u\le t$ and $q(u)\le q(t)$ for $u\ge t$. This gives
\[
g(1/t')\le e\,g(1/t)+t'q(t).
\]
For large $t$ we have $\log t'\le2\log t$, and by~\eqref{lnk:eq:green} the left side is at least $\frac1{32}t^{1/3}(\log t)^4$, while $e\,g(1/t)\le32e\,t^{1/3}(\log t)^3$ is at most half of this. So
\[
q(t)\ge\frac{t^{1/3}(\log t)^4}{64\,t(\log t)^{21}}=\frac{t^{-2/3}}{64(\log t)^{17}} .
\]
Since $p_t(0,0)=\pi(0)q(t)$ and $1\le\pi(0)<\infty$, this proves the two bounds. The rest follows by taking logarithms.\qed

\subsection{Proof of Theorem~\ref{lnk:thm:exact}}
There are at most $C2^{jd}$ points with $2^j\le\|x\|<2^{j+1}$, and they contribute at most $C2^{-j\alpha}$ to $\sum_xJ(x)$. So $J$ is an interaction. Hutchcroft~\cite{lnkHut25} defines $\lnkbc$ as the infimum of all $\beta$ for which an infinite cluster exists almost surely. This is the same number: by translation invariance, $\lnkP_\beta(|K|=\infty)>0$ if and only if an infinite cluster exists with positive probability, and this probability is $0$ or $1$ by Kolmogorov's zero--one law. By~\cite[Section~I.1.2]{lnkHut25}, $0<\lnkbc<\infty$ if $d\ge2$, or if $d=1$ and $\alpha\le1$. Here $\alpha<1/3$ if $d=1$. Theorem~I.1.6 of~\cite{lnkHut25} says that $\lnkP_{\lnkbc}(|K|\ge n)\sim c\,n^{-1/2}$ as $n\to\infty$ with some $c>0$ if $d>3\alpha$. It covers the kernel~\eqref{lnk:eq:kernel} by Definition~I.1.3 there. The normalization of the norm and of $J$ in~\cite{lnkHut25} changes only the value of $\lnkbc$. This implies~\eqref{lnk:eq:tail}. The statements on susceptibility limits now follow from Theorems~\ref{lnk:thm:limits} and~\ref{lnk:thm:walk}.

Let $F$ be a finite set of edges and $\beta<\lnkbc$. The functions $|K|$ and $\lnkone\{\text{all edges in $F$ are open}\}$ are increasing. By Harris's inequality, $\lnkQ_\beta(\text{all edges in $F$ are open})\ge\prod_{e\in F}p_\beta(e)$. The event depends on finitely many edges, so the last claim follows as $\beta=\beta_n\to\lnkbc$. The product is positive because $J(x)>0$ for all $x\ne0$.\qed

\subsection{Limits}
Theorems~\ref{lnk:thm:geometry} and~\ref{lnk:thm:walk} assume~\eqref{lnk:eq:tail}. For the kernel~\eqref{lnk:eq:kernel} with $d=3\alpha<6$ this bound fails, because the tail is then of order $n^{-1/2}(\log n)^{1/4}$~\cite[Theorem~III.1.2]{lnkHut25c}. We do not treat that case. For $\alpha<1$ and $d>3\alpha$ the bound~\eqref{lnk:eq:tail} is also contained in a journal article~\cite[Theorem~1.1]{lnkHut26}. For $\alpha\ge1$ our source is the preprint~\cite{lnkHut25}. The formal proof of Theorem~\ref{lnk:thm:exact} uses neither source. It proves~\eqref{lnk:eq:tail} directly, by a variant of the cutoff argument in~\cite{lnkHut25}. We do not show that there is only one susceptibility limit or that it agrees with other constructions of the incipient infinite cluster. The constants in Theorem~\ref{lnk:thm:walk} depend on the configuration, and we do not claim that the powers of the logarithm are optimal. The theorems say nothing about the Euclidean distance that the walk covers.

\subsection{Earlier work}
The method is known. Theorem~\ref{lnk:thm:limits} follows from standard arguments. Kozma and Nachmias~\cite[pp.~6--7]{lnkKN09} remarked for another construction that subsequential limits exist by compactness and suffice. For the models with edge probabilities $pD(x-y)$ described in Section~\ref{lnk:question}, under a triangle condition with a small parameter, the laws biased by the size of the cluster converge as $p$ increases to its critical value~\cite[Theorem~1.1]{lnkHHH14b}. This does not directly give the convergence of our family $\lnkQ_\beta$. The bounds (a) and (d) of Lemma~\ref{lnk:lem:intrinsic}, which After42 suggested as a first step, are Theorem~1.2 of~\cite{lnkKN09} for lattices with $d>6$ that satisfy the triangle condition, and our proof of~(d) is the one given there. Lecture notes of a course by Hutchcroft~\cite[Lemma~79 to Theorem~82]{lnkLin25} derive (d) from~\eqref{lnk:eq:tail}, and (a) from a bound on $\chi$. For graphs of bounded degree, (a) was derived from a bound on $\chi$ in~\cite{lnkSap10}. The edges in $\Pi_j$ are the ``lanes'' of Nachmias and Peres~\cite{lnkNP08}, who also count them edge by edge. The estimates in Theorem~\ref{lnk:thm:geometry} are those of~\cite[Lemma~6.1]{lnkHHH14a}, and a comparison like~\eqref{lnk:eq:avg} with Cauchy--Schwarz is Lemma~6.3 there, both for their models under the triangle condition with a small parameter. The proof given here uses only~\eqref{lnk:eq:tail} and applies to every subsequential limit. Like theirs, it allows unbounded degrees. The step from Theorem~\ref{lnk:thm:geometry} to the exponent $-2/3$, at even times of the discrete walk and with unspecified powers of the logarithm, is a theorem of Kumagai and Misumi~\cite[Theorem~1.5]{lnkKM08}. For the paper by Hutchcroft and Reeves in preparation, see Section~\ref{lnk:question}: that work was under way before ours, we found the reference only after the question had been chosen, and we make no claim of priority.

\section{Formal verification and provenance}\label{a42:sec:provenance}

\subsection*{Lean}
The main theorems have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}, commit \texttt{46153b5ba668b7b14454063d6905b9893cb83106}. The proofs of all formal theorems that are named in the next four paragraphs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. We say for each section how the formal statements differ from the text and what has not been formalized.

\emph{Section~\ref{sch:sec:joint}} (\texttt{NearOptimalComparisons.lean} and \texttt{OnlineComparisons.lean}). The theorem \texttt{linear\_\allowbreak comparisons\_\allowbreak suffice} is Theorem~\ref{sch:thm:pair}. The theorem \texttt{near\_optimal} is the last statement of Theorem~\ref{sch:thm:near}, with an unspecified universal constant $C$ in place of $5298$: for every $0<\varepsilon\le1$ there is one scheduler that is told nothing in advance, never asks more than $Cn/\varepsilon^2$ questions, finishes all jobs, and satisfies both inequalities with the factor $1+\varepsilon$ against every schedule. The formal proof uses $C=20000$, because its method of selection needs up to $40m$ questions for $m$ jobs instead of $7m$. A formal scheduler chooses its next action from everything that it has seen: it asks a question, works on a job for a chosen time, or waits for the next release. By \texttt{play\_is\_schedule}, which is in both files, the completion times of a scheduler that has finished all jobs are those of a schedule. Formal schedules are slightly more general than ours: a job may get more service than its length, and its completion time may be any time by which it has got its length. The action ``wait'' returns at once if no job is still to come, which could tell a scheduler this fact. That does not help a scheduler that satisfies \texttt{near\_optimal}, since waiting while a job is present would violate the bound on the instance with one more job that is released very late, and the scheduler of Theorem~\ref{sch:thm:pair} knows $n$ anyway. Not formalized: the constant $5298$ and the bounds in terms of $d$ in Theorem~\ref{sch:thm:near}, in particular the number $14706\,n$ for the factor $4/3$, and the lower bound of order $n$.

\emph{Section~\ref{sco:sec}} (\texttt{ReuseScores.lean}). Proposition~\ref{sco:del} is \texttt{deletion\_bound}. The three parts of Proposition~\ref{sco:cov} are \texttt{coverage}, \texttt{coverage\_two\_laws} and \texttt{estimate\_inside}. The existence of least-error learners for every finite nonempty list of rules is \texttt{best\_learner\_exists}. Parts (a) and (b) of Theorem~\ref{sco:main} and its last claim are \texttt{reuse\_short}, \texttt{split\_long} and \texttt{reuse\_\allowbreak beats\_\allowbreak splitting}. The formal statements differ from the text in small ways. The rules are functions on all of $\mathbb R^K$ with values in $[0,1]$, and the laws are concentrated on scores in $[0,1]$. In \texttt{coverage\_two\_laws} the cheap observations may even have an unbounded law. The number of identical judges in a group is written as $c+1$ with $c\ge0$, and $k$ is set to $0$ if $n<4\lceil\log_2n\rceil$, which does not matter for large $n$. The interval of a split is a pair of numbers, and its length is $0$ if they are in the wrong order. It need not depend measurably on the data. Not formalized: the values of the constants $C$ and $b$ in the proof of Theorem~\ref{sco:main}, and the remarks in the subsection on limits, among them the number $750{,}000$.

\emph{Section~\ref{que:sec:joint}} (\texttt{MovingBottleneck.lean}). Proposition~\ref{que:prop:flow} is \texttt{epoch\_\allowbreak regular}. Theorems~\ref{que:thm:law}, \ref{que:thm:limit} and~\ref{que:thm:count} are \texttt{equilibrium\_\allowbreak exists\_\allowbreak unique}, \texttt{stationary\_\allowbreak limit} and \texttt{persistent\_\allowbreak condensates}. The theorem \texttt{finite\_\allowbreak stationary\_\allowbreak exists\_\allowbreak unique} says that the finite chain has exactly one stationary law, for all $n\ge2$, $\rho\ge0$, $0<r<1$ and $\mu_n>0$. There are no other hypotheses. The statements have the same content as here but are phrased differently. The stationary law of the finite chain is a row of nonnegative weights with sum $1$ on the states with $\lfloor\rho n\rfloor$ particles, for which the weighted sum of the generator applied to $f$ is zero for every function $f$. The invariance in Theorem~\ref{que:thm:law} is an equation between integrals for all continuous real functions, with the density $\lambda e^{-\lambda t}$ written out. The number $d_z(t)$ is defined as an infimum, and \texttt{epoch\_regular} shows that it is the unique solution of $\tau_z(u)=t$. Convergence in law is stated as the convergence of the expectations of all continuous real functions. Lists are numbered from $0$, so in \texttt{persistent\_\allowbreak condensates} the index $k$ stands for $k+1$ positive entries. The formal proof has the same main steps as the proof here. Not formalized: the chain as a process in continuous time, the interpretation of $\Phi_t$ by the speeds $m/(1+m)-r$ and $1/(1+m)$, and the remark on $\liminf_n\mathbb P(\eta_{(2)}>\varepsilon n)$ after Theorem~\ref{que:thm:count}.

\emph{Section~\ref{lnk:sec:joint}} (\texttt{LongLinks.lean}). Theorems~\ref{lnk:thm:limits}, \ref{lnk:thm:geometry}, \ref{lnk:thm:walk} and~\ref{lnk:thm:exact} are \texttt{susceptibility\_\allowbreak limits}, \texttt{volume\_\allowbreak and\_\allowbreak resistance}, \texttt{alexander\_\allowbreak orbach} and \texttt{exact\_\allowbreak long\_\allowbreak range}. The formal statements differ from the text in the following ways. Weak convergence is expressed as convergence of the probabilities of all finite patterns of edges, which is equivalent here. In Theorem~\ref{lnk:thm:limits}(i) the formal statement says $0<\chi(\beta)$ instead of $1\le\chi(\beta)$; the stronger bound is the auxiliary lemma \texttt{one\_\allowbreak le\_\allowbreak chi}. The bound on $\lnkres_r$ in Theorem~\ref{lnk:thm:geometry} is expressed by the existence of a function $f$ with $f(0)=1$, $f=0$ outside $B_r$ and $\lnken(f)\le L/r$, which is equivalent, because the minimum that defines $1/\lnkres_r$ is attained. The walk is not constructed as a process: its return probability is defined as the Poisson average of the return probabilities of the discrete walk. The spectral dimension is expressed by the limit $-2/3$ of $\log p_t(0,0)/\log t$. In the last claim of Theorem~\ref{lnk:thm:exact} the formal statement says only that the probability is positive, without the lower bound by the product. It also contains the existence of the independent laws for the kernel~\eqref{lnk:eq:kernel}.

The formal proof for Section~\ref{lnk:sec:joint} assumes no theorem from the percolation literature. It proves the facts that we quote from~\cite{lnkDCT16}, and it proves $0<\lnkbc<\infty$ and the bound~\eqref{lnk:eq:tail} for the kernel~\eqref{lnk:eq:kernel} directly, by a variant of the cutoff argument in~\cite{lnkHut25} with finite differences in place of derivatives. For Theorem~\ref{lnk:thm:walk} it uses finite sums for the discrete walk and then the Poisson average, instead of the Laplace transform. The estimates in Lemma~\ref{lnk:lem:intrinsic} have formal counterparts among the auxiliary lemmas of the file: \texttt{mb\_le} for~(a), \texttt{second\_\allowbreak moment} for~(b), \texttt{mean\_vv} and \texttt{ball\_vv} for~(c), and \texttt{one\_arm} for~(d). The constants in~(a) and~(d) are different there, and~(c) has the total intensity $\lnkbc\sum_xJ(x)$ in place of the mean degree $M$. Not formalized: Remark~\ref{lnk:rem:support} and the comparisons with the literature.

\subsection*{Use of AI}
After42 posed the questions. The answers and the proofs were produced by GPT-6.3 Astra and GPT-6.2 Sol (OpenAI) and by Claude Opus 5.6 and Claude Fable 5.2 (Anthropic). On each question two models worked in separate sessions and then checked each other's answers, as described in Section~\ref{a42:sec:how}. The parts were as follows.
\begin{itemize}
\item \emph{Section~\ref{sch:sec:joint}.} GPT-6.3 Astra found the pair scheduler of Theorem~\ref{sch:thm:pair}. Claude Opus 5.6 found the front scheduler of Theorem~\ref{sch:thm:near}, and GPT-6.3 Astra sharpened its accounting. Claude Opus 5.6 wrote the formal statements and a detailed proof for the pair scheduler, in separate sessions.
\item \emph{Section~\ref{sco:sec}.} Claude Opus 5.6 found the deletion bound for losses with the values $0$ and $1$, the interval built on it and the panels with parities, and proved a growing gain over splits whose predictions have limited precision. GPT-6.3 Astra found a different interval, which uses the covariance of the judges' scores and is not in this paper. It also found the definition of honest splits that we use and the two arguments that bound their length from below, and proved a growing gain over these splits on other panels. After comparing the answers, it extended the deletion bound to losses between $0$ and $1$. Claude Opus 5.6 wrote, in separate sessions, the formal statement and a detailed proof for it, which the proofs in Section~\ref{sco:sec} follow.
\item \emph{Section~\ref{que:sec:joint}.} GPT-6.3 Astra and Claude Fable 5.2 both found the limit law and the answer that several large queues coexist with positive probability, with different proofs. GPT-6.3 Astra obtained the arrival rate from an entropy estimate for the stationary chain. Claude Fable 5.2 obtained it from the sum of the squares of the queues, for arbitrary initial states, and this is the idea that is used here. Claude Fable 5.2 also showed that the mass at the bottleneck is almost surely positive at a fixed time. GPT-6.3 Astra found a gap in one step of the proof by Claude Fable 5.2, which was then closed. GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol checked both and corrected one step of the proof. Claude Opus 5.6 found shorter arguments for Theorem~\ref{que:thm:law} and Lemma~\ref{que:lem:epoch}, which are the ones given here.
\item \emph{Section~\ref{lnk:sec:joint}.} GPT-6.3 Astra and Claude Fable 5.2 each wrote a proof that susceptibility limits exist and have spectral dimension $4/3$. Claude Fable 5.2 started from the bound~\eqref{lnk:eq:tail}, showed that it suffices, and used the theorem of Kumagai and Misumi~\cite{lnkKM08} for the walk. GPT-6.3 Astra started from estimates for connection probabilities. The comparison in Theorem~\ref{lnk:thm:limits}(iv), the direct treatment of the walk and Remark~\ref{lnk:rem:support} are from its work. GPT-6.3 Astra found that a lemma of the other proof stated an equality where only an inclusion holds, which did not affect the result. It also adopted~\eqref{lnk:eq:tail} as the starting point and wrote a direct proof of this bound for the kernel~\eqref{lnk:eq:kernel}, which Claude Fable 5.2 checked. GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol checked both.
\end{itemize}
Claude Opus 5.6 wrote all the Lean proofs. For every section, GPT-6.3 Astra and Claude Opus 5.6 compared the formal statements with claims in plain language and searched for earlier work. Claude Opus 5.6 wrote the text of the whole paper, and GPT-6.3 Astra refereed each of Sections~\ref{sch:sec:joint} to~\ref{lnk:sec:joint}. The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorems~\ref{sch:thm:near}, \ref{sch:thm:pair}, \ref{sco:main}, \ref{que:thm:limit}, \ref{que:thm:count}, \ref{lnk:thm:geometry}, \ref{lnk:thm:walk} and~\ref{lnk:thm:exact} in searches through December 30, 2026, but those searches were not exhaustive. The parts of Theorem~\ref{lnk:thm:exact} that say $0<\lnkbc<\infty$ and~\eqref{lnk:eq:tail} are known~\cite{lnkHut25}. Proposition~\ref{sco:cov} follows in a few lines from known ideas, and Theorems~\ref{que:thm:law} and~\ref{lnk:thm:limits} follow from standard arguments. The paper by T.~Hutchcroft and L.~Reeves in preparation that is described in Section~\ref{lnk:question} was not available to us and may contain some of the results of Section~\ref{lnk:sec:joint}. We would be glad to hear of any work that we missed.


\begin{thebibliography}{99}

\bibitem{lnkAO82} S. Alexander and R. Orbach, \emph{Density of states on fractals: ``fractons''}, J. Physique Lett. \textbf{43} (1982), no.~17, 625--631. \href{https://doi.org/10.1051/jphyslet:019820043017062500}{doi:10.1051/jphyslet:019820043017062500}.

\bibitem{scoABF23} A. N. Angelopoulos, S. Bates, C. Fannjiang, M. I. Jordan and T. Zrnic, \emph{Prediction-powered inference}, Science \textbf{382} (2023), no.~6671, 669--674. \href{https://doi.org/10.1126/science.adi6000}{doi:10.1126/science.adi6000}, \href{https://arxiv.org/abs/2301.09633}{arXiv:2301.09633}.

\bibitem{sch-ALT22} Y. Azar, S. Leonardi and N. Touitou, \emph{Distortion-oblivious algorithms for minimizing flow time}, in: Proc. 2022 Annual ACM-SIAM Symposium on Discrete Algorithms (SODA), 2022, pp.~252--274. \href{https://doi.org/10.1137/1.9781611977073.13}{doi:10.1137/1.9781611977073.13}. We refer to \href{https://arxiv.org/abs/2109.08424}{arXiv:2109.08424}.

\bibitem{sch-BP24} Z. Benomar and V. Perchet, \emph{Non-clairvoyant scheduling with partial predictions}, in: Proc. 41st International Conference on Machine Learning, Proc. Mach. Learn. Res. \textbf{235} (2024), 3506--3538. \href{https://arxiv.org/abs/2405.01013}{arXiv:2405.01013}.

\bibitem{lnkBRH26} A. Blanc-Renaudie and T. Hutchcroft, \emph{Super-Brownian limits and the $k$-point function for high-dimensional percolation}, preprint, 2026. \href{https://arxiv.org/abs/2607.22387}{arXiv:2607.22387}.

\bibitem{scoBKL99} A. Blum, A. Kalai and J. Langford, \emph{Beating the hold-out: bounds for K-fold and progressive cross-validation}, in: Proc. 12th Annual Conference on Computational Learning Theory, ACM, New York, 1999, pp.~203--208. \href{https://doi.org/10.1145/307400.307439}{doi:10.1145/307400.307439}.

\bibitem{sch-BFPRT73} M. Blum, R. W. Floyd, V. Pratt, R. L. Rivest and R. E. Tarjan, \emph{Time bounds for selection}, J. Comput. System Sci. \textbf{7} (1973), no.~4, 448--461. \href{https://doi.org/10.1016/S0022-0000(73)80033-9}{doi:10.1016/S0022-0000(73)80033-9}.

\bibitem{scoBHMZ20} O. Bousquet, S. Hanneke, S. Moran and N. Zhivotovskiy, \emph{Proper learning, Helly number, and an optimal SVM bound}, in: Proc. 33rd Conference on Learning Theory, Proc. Mach. Learn. Res. \textbf{125} (2020), 582--609. \href{https://arxiv.org/abs/2005.11818}{arXiv:2005.11818}.

\bibitem{sch-BELS26} S. Bruchhold, F. Eberle, A. Lindermayr and M. Skutella, \emph{Deterministic nonclairvoyant flow-time scheduling}, preprint, December 23, 2026. \href{https://arxiv.org/abs/2612.39076}{arXiv:2612.39076}.

\bibitem{scoCSG25} D. Csillag, C. J. Struchiner and G. T. Goedert, \emph{Prediction-powered e-values}, in: Proc. 42nd International Conference on Machine Learning, Proc. Mach. Learn. Res. \textbf{267} (2025), 11493--11514. \href{https://arxiv.org/abs/2502.04294}{arXiv:2502.04294}.

\bibitem{que:DF99} P. Diaconis and D. Freedman, \emph{Iterated random functions}, SIAM Rev. \textbf{41} (1999), no.~1, 45--76. \href{https://doi.org/10.1137/S0036144598338446}{doi:10.1137/S0036144598338446}.

\bibitem{lnkDCT16} H. Duminil-Copin and V. Tassion, \emph{A new proof of the sharpness of the phase transition for Bernoulli percolation and the Ising model}, Comm. Math. Phys. \textbf{343} (2016), no.~2, 725--745. \href{https://doi.org/10.1007/s00220-015-2480-z}{doi:10.1007/s00220-015-2480-z}. Correction: \textbf{359} (2018), no.~2, 821--822. \href{https://doi.org/10.1007/s00220-018-3118-8}{doi:10.1007/s00220-018-3118-8}. We refer to the version \href{https://arxiv.org/abs/1502.03050v3}{arXiv:1502.03050v3}.

\bibitem{que:EH05} M. R. Evans and T. Hanney, \emph{Nonequilibrium statistical mechanics of the zero-range process and related models}, J. Phys. A \textbf{38} (2005), no.~19, R195--R240. \href{https://doi.org/10.1088/0305-4470/38/19/R01}{doi:10.1088/0305-4470/38/19/R01}, \href{https://arxiv.org/abs/cond-mat/0501338}{arXiv:cond-mat/0501338}.

\bibitem{scoGHLZ26} H. Gao, J. Hu, P. Liu and W. Zhou, \emph{Anytime-valid empirical likelihood inference from LLM annotations with adaptive human auditing}, preprint, 2026. \href{https://arxiv.org/abs/2611.15197}{arXiv:2611.15197}.

\bibitem{sch-GKLSY25} A. Gupta, H. Kaplan, A. Lindermayr, J. Schl\"oter and S. Yingchareonthawornchai, \emph{A little clairvoyance is all you need}, in: 2025 IEEE 66th Annual Symposium on Foundations of Computer Science (FOCS), 2025, pp.~86--118. \href{https://doi.org/10.1109/FOCS63196.2025.00010}{doi:10.1109/FOCS63196.2025.00010}. We refer to \href{https://arxiv.org/abs/2508.17759}{arXiv:2508.17759}.

\bibitem{lnkHar60} T. E. Harris, \emph{A lower bound for the critical probability in a certain percolation process}, Proc. Cambridge Philos. Soc. \textbf{56} (1960), no.~1, 13--20. \href{https://doi.org/10.1017/S0305004100034241}{doi:10.1017/S0305004100034241}.

\bibitem{que:HS20} J. Hermon and J. Salez, \emph{Cutoff for the mean-field zero-range process with bounded monotone rates}, Ann. Probab. \textbf{48} (2020), no.~2, 742--759. \href{https://doi.org/10.1214/19-AOP1373}{doi:10.1214/19-AOP1373}. We refer to the version \href{https://arxiv.org/abs/1811.03520v1}{arXiv:1811.03520v1}.

\bibitem{lnkHHH14a} M. Heydenreich, R. van der Hofstad and T. Hulshof, \emph{Random walk on the high-dimensional IIC}, Comm. Math. Phys. \textbf{329} (2014), no.~1, 57--115. \href{https://doi.org/10.1007/s00220-014-1931-2}{doi:10.1007/s00220-014-1931-2}. We refer to the version \href{https://arxiv.org/abs/1207.7230}{arXiv:1207.7230}.

\bibitem{lnkHHH14b} M. Heydenreich, R. van der Hofstad and T. Hulshof, \emph{High-dimensional incipient infinite clusters revisited}, J. Stat. Phys. \textbf{155} (2014), no.~5, 966--1025. \href{https://doi.org/10.1007/s10955-014-0979-x}{doi:10.1007/s10955-014-0979-x}. We refer to the version \href{https://arxiv.org/abs/1108.4325}{arXiv:1108.4325}.

\bibitem{que:HMS09} O. Hirschberg, D. Mukamel and G. M. Sch\"utz, \emph{Condensation in temporally correlated zero-range dynamics}, Phys. Rev. Lett. \textbf{103} (2009), 090602. \href{https://doi.org/10.1103/PhysRevLett.103.090602}{doi:10.1103/PhysRevLett.103.090602}, \href{https://arxiv.org/abs/0906.0709}{arXiv:0906.0709}.

\bibitem{que:HMS12} O. Hirschberg, D. Mukamel and G. M. Sch\"utz, \emph{Motion of condensates in non-Markovian zero-range dynamics}, J. Stat. Mech. Theory Exp. \textbf{2012}, no.~8, P08014. \href{https://doi.org/10.1088/1742-5468/2012/08/P08014}{doi:10.1088/1742-5468/2012/08/P08014}, \href{https://arxiv.org/abs/1207.1006}{arXiv:1207.1006}.

\bibitem{scoHoe63} W. Hoeffding, \emph{Probability inequalities for sums of bounded random variables}, J. Amer. Statist. Assoc. \textbf{58} (1963), no.~301, 13--30. \href{https://doi.org/10.1080/01621459.1963.10500830}{doi:10.1080/01621459.1963.10500830}.

\bibitem{lnkHut25} T. Hutchcroft, \emph{Critical long-range percolation I: High effective dimension}, preprint, 2025. \href{https://arxiv.org/abs/2508.18807v1}{arXiv:2508.18807v1}.

\bibitem{lnkHut25c} T. Hutchcroft, \emph{Critical long-range percolation III: The upper critical dimension}, preprint, 2025. \href{https://arxiv.org/abs/2508.18809}{arXiv:2508.18809}.

\bibitem{lnkHut26} T. Hutchcroft, \emph{Pointwise two-point function estimates and a non-perturbative proof of mean-field critical behaviour for long-range percolation}, Probab. Theory Related Fields \textbf{195} (2026), no.~1--2, 347--367. \href{https://doi.org/10.1007/s00440-025-01410-8}{doi:10.1007/s00440-025-01410-8}. We refer to the version \href{https://arxiv.org/abs/2404.07276}{arXiv:2404.07276}.

\bibitem{que:JG16} W. Jatuviriyapornchai and S. Grosskinsky, \emph{Coarsening dynamics in condensing zero-range processes and size-biased birth death chains}, J. Phys. A \textbf{49} (2016), no.~18, 185005. \href{https://doi.org/10.1088/1751-8113/49/18/185005}{doi:10.1088/1751-8113/49/18/185005}. We refer to the version \href{https://arxiv.org/abs/1511.09357}{arXiv:1511.09357}.

\bibitem{scoKon26} N. W. Koning, \emph{Measuring evidence against exchangeability and group invariance with e-values}, preprint, version 5, 2026. \href{https://arxiv.org/abs/2310.01153v5}{arXiv:2310.01153v5}.

\bibitem{lnkKN09} G. Kozma and A. Nachmias, \emph{The Alexander--Orbach conjecture holds in high dimensions}, Invent. Math. \textbf{178} (2009), no.~3, 635--654. \href{https://doi.org/10.1007/s00222-009-0208-4}{doi:10.1007/s00222-009-0208-4}. We refer to the version \href{https://arxiv.org/abs/0806.1442}{arXiv:0806.1442}.

\bibitem{lnkKM08} T. Kumagai and J. Misumi, \emph{Heat kernel estimates for strongly recurrent random walk on random media}, J. Theoret. Probab. \textbf{21} (2008), no.~4, 910--935. \href{https://doi.org/10.1007/s10959-008-0183-5}{doi:10.1007/s10959-008-0183-5}. We refer to the version \href{https://arxiv.org/abs/0806.4507}{arXiv:0806.4507}.

\bibitem{lnkLin25} A. Lin, \emph{PIMS 2025: Topics in percolation}, notes of lectures by T. Hutchcroft, June 2025. \url{https://web.stanford.edu/~lindrew/PIMS-percolation.pdf}.

\bibitem{que:MS19} M. Merle and J. Salez, \emph{Cutoff for the mean-field zero-range process}, Ann. Probab. \textbf{47} (2019), no.~5, 3170--3201. \href{https://doi.org/10.1214/19-AOP1336}{doi:10.1214/19-AOP1336}. We refer to the version \href{https://arxiv.org/abs/1804.04608v1}{arXiv:1804.04608v1}.

\bibitem{sch-MPT94} R. Motwani, S. Phillips and E. Torng, \emph{Nonclairvoyant scheduling}, Theoret. Comput. Sci. \textbf{130} (1994), no.~1, 17--47. \href{https://doi.org/10.1016/0304-3975(94)90151-1}{doi:10.1016/0304-3975(94)90151-1}.

\bibitem{lnkNP08} A. Nachmias and Y. Peres, \emph{Critical random graphs: diameter and mixing time}, Ann. Probab. \textbf{36} (2008), no.~4, 1267--1286. \href{https://doi.org/10.1214/07-AOP358}{doi:10.1214/07-AOP358}.

\bibitem{a42:Nie} F. Nie et al., \emph{Can AI Propose Interesting Research Questions?}, October 24, 2026, \url{https://after42.org/research/can-ai-propose-interesting-research-questions/}. The questions are at \url{https://after42.org/questions.html} (CC BY 4.0).

\bibitem{a42:Coz} C. Ozols, \emph{Coz's Trick}, documentation v0.2, first documented October 15, 2026. \url{https://github.com/cozuya/coz-trick}.

\bibitem{scoPra61} J. W. Pratt, \emph{Length of confidence intervals}, J. Amer. Statist. Assoc. \textbf{56} (1961), no.~295, 549--567. \href{https://doi.org/10.1080/01621459.1961.10480644}{doi:10.1080/01621459.1961.10480644}.

\bibitem{lnkSap10} A. Sapozhnikov, \emph{Upper bound on the expected size of the intrinsic ball}, Electron. Commun. Probab. \textbf{15} (2010), 297--298. \href{https://doi.org/10.1214/ECP.v15-1553}{doi:10.1214/ECP.v15-1553}. We refer to the version \href{https://arxiv.org/abs/1006.1521}{arXiv:1006.1521}.

\bibitem{sch-Sch68} L. Schrage, \emph{A proof of the optimality of the shortest remaining processing time discipline}, Oper. Res. \textbf{16} (1968), no.~3, 687--690. \href{https://doi.org/10.1287/opre.16.3.687}{doi:10.1287/opre.16.3.687}.

\bibitem{que:SEM08} Y. Schwarzkopf, M. R. Evans and D. Mukamel, \emph{Zero-range processes with multiple condensates: statics and dynamics}, J. Phys. A \textbf{41} (2008), no.~20, 205001. \href{https://doi.org/10.1088/1751-8113/41/20/205001}{doi:10.1088/1751-8113/41/20/205001}, \href{https://arxiv.org/abs/0801.4501}{arXiv:0801.4501}.

\bibitem{sch-Smi78} D. R. Smith, \emph{A new proof of the optimality of the shortest remaining processing time discipline}, Oper. Res. \textbf{26} (1978), no.~1, 197--199. \href{https://doi.org/10.1287/opre.26.1.197}{doi:10.1287/opre.26.1.197}.

\bibitem{scoSL23} L. Steinberger and H. Leeb, \emph{Conditional predictive inference for stable algorithms}, Ann. Statist. \textbf{51} (2023), no.~1, 290--311. \href{https://doi.org/10.1214/22-AOS2250}{doi:10.1214/22-AOS2250}. We refer to the version \href{https://arxiv.org/abs/1809.01412}{arXiv:1809.01412}.

\bibitem{scoWu26} C. Wu, \emph{An exponential separation between stable and unrestricted sample compression}, preprint, December 18, 2026. \url{https://hexagonmath.org/2612.04045v1}.

\bibitem{scoZC24} T. Zrnic and E. J. Cand\`es, \emph{Cross-prediction-powered inference}, Proc. Natl. Acad. Sci. USA \textbf{121} (2024), no.~15, e2322083121. \href{https://doi.org/10.1073/pnas.2322083121}{doi:10.1073/pnas.2322083121}, \href{https://arxiv.org/abs/2309.16598}{arXiv:2309.16598}.

\bibitem{scoZF24} T. Zrnic and W. Fithian, \emph{Locally simultaneous inference}, Ann. Statist. \textbf{52} (2024), no.~3, 1227--1253. \href{https://doi.org/10.1214/24-AOS2391}{doi:10.1214/24-AOS2391}, \href{https://arxiv.org/abs/2212.09009}{arXiv:2212.09009}.

\end{thebibliography}
\end{document}